\documentclass[12pt,a4paper]{article}
\usepackage[textwidth=142mm,textheight=221mm,headheight=16pt,headsep=8mm,footskip=13mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr,booktabs,array}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Projective Schemes and Correspondences as Quot Schemes on the Plane},pdfauthor={David Ganz},pdfsubject={Simple uniform Steiner bundles and flags of quotients},pdfkeywords={Quot schemes, quiver Grassmannians, Steiner bundles, Kronecker quivers, reflection functors, uniform bundles}}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbf P}

\newcommand{\LL}{\mathcal L}
\newcommand{\ZZ}{\mathbf Z}

\newcommand{\OO}{\mathcal O}

\newcommand{\tr}{\mathsf T}

\newcommand{\dlt}{\mathrel{\lessdot}}
\newcommand{\xto}[1]{\xrightarrow{#1}}

\newcommand{\HHom}{\mathcal{H}\!om}
\newcommand{\EEnd}{\mathcal{E}\!nd}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Quot}{Quot}
\DeclareMathOperator{\Flag}{Flag}
\DeclareMathOperator{\Inv}{Inv}

\DeclareMathOperator{\Pic}{Pic}
\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Projective Schemes and Correspondences\\[4pt] as Quot Schemes on the Plane\par}
\medskip
{\large\color{sea}Simple uniform Steiner bundles and flags of quotients\par}
\bigskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
Every closed subscheme of projective space over a noetherian affine
base is the full relative Quot scheme for a fixed Hilbert polynomial
of a vector bundle on the projective plane. The bundle can be taken
geometrically simple, uniform and slope semistable of slope $2/3$,
with natural cohomology and a linear presentation. Every quotient
in the scheme and every kernel is locally free.

Given a closed correspondence between two projective schemes, we
realize the schemes as two full Quot schemes of one such bundle.
Its two-step flag Quot scheme is the given correspondence, with
the prescribed projections. This holds simultaneously for the
cover relations of any finite partially ordered set. In particular
every projective scheme is a flag Quot scheme with both endpoint
Quot schemes projective spaces.

The proof encodes several subrepresentation functors by two
endomorphisms. Reflection preserves all equality cases of a
dimension inequality. Regularity and saturation recover them from
arbitrary coherent quotients. Iteration gives infinitely many
slopes. We also compute the induced polarizations and obtain
determinantal realizations by nets of alternating forms.
\end{abstract}
\medskip
\noindent\textbf{\color{ink}An arithmetic example.}
For every prime $p$ and every $a\ge1$ a rank-$48$ bundle on
$\PP^2_{\ZZ}$ has a full Quot scheme isomorphic to
$\Spec(\ZZ/p^a)$. Its line splittings and all its fibrewise
cohomology dimensions are independent of $p$ and $a$.

\clearpage
\tableofcontents

\section{Quotients of one bundle}\label{sec:intro}

A vector bundle on a plane determines a bundle on every line,
a cohomology table and, if semistable, an associated graded
object. How much do these data tell us about the geometry of its
quotients? For the bundles considered here all three data can stay
fixed while a Quot scheme varies through the zero schemes of an
arbitrary system of quadrics of fixed format. There is a related
question about two Quot schemes of the same bundle. Even when both
are projective spaces, the condition that one quotient factor through
the other can impose arbitrary projective equations.

\subsection{The first slope}

Let $S=\Spec R$ be noetherian and write $\pi:\PP^2_S\to S$ for
the projection. Throughout, a projective $S$-scheme comes with a
closed embedding in some $\PP^N_S$. The relative Quot scheme
$\Quot^{P}(E)$ parametrizes coherent quotients of $E$ flat over
the parameter scheme, of fibrewise Hilbert polynomial $P$ with
respect to $\OO(1)$. The precise convention on arbitrary test
schemes is given in Section~\ref{sec:conventions}. Put
\begin{equation}\label{eq:P}
 P_j(z)=j\left(5\binom{z+2}{2}-2\binom{z+1}{2}\right).
\end{equation}
The leading term gives rank $3j$. The degree of the first Chern
class is $2j$.

\begin{main}\label{main:A}
For any projective $S$-scheme $X$ there are integers $0<r<n$ and
an exact sequence of bundles on $\PP^2_S$
\begin{equation}\label{eq:main}
 0\longrightarrow\OO(-1)^{2n}
 \xto{x_1b_1+x_2b_2+x_3b_3}
 \OO^{5n}\longrightarrow E\longrightarrow0
\end{equation}
such that $\Quot^{P_{n-r}}(E)\simeq X$ over $S$. This
identification commutes with arbitrary base change. Moreover,
\begin{enumerate}
\item on each geometric fibre $E$ is simple, slope semistable
and Gieseker semistable, with natural cohomology,
\item on every geometric line $L$ its splitting is
\[
                 E|_L\simeq\OO_L(1)^{2n}\oplus\OO_L^n,
\]
\item the universal quotient and its kernel are vector bundles.
On geometric fibres they have the presentations, semistability,
splittings and cohomology property above, with $n$ replaced by
$n-r$ and $r$, respectively.
\end{enumerate}
If $X$ is given by $c$ quadrics in $d$ coordinates, $n$ can be
taken $O(d(d+c))$. The matrices $b_i$ can then be chosen affine
linear in the coefficients, with a single formula over $\ZZ$.
For fixed $d,c$ the associated graded bundle for slope stability
over each algebraically closed field is independent of the coefficients.
\end{main}

Here natural cohomology means that at any integer twist at most
one cohomology group is nonzero. Simplicity means that all
endomorphisms are scalar. The statement includes the empty scheme
and schemes that fail to be flat over $S$. In particular it retains
embedded components, infinitesimal structure and changes of
characteristic. The slope of the proper quotients in the theorem
equals the slope of the bundle, so slope stability of the bundle
would rule out the nonempty cases.

\subsection{Correspondences}

Fix two quotients over a common parameter scheme, with kernels
$F$ and $F'$. The first quotient factors through the second exactly
when $F'\subset F$. We order the kernels by inclusion. Thus our
flags are written in the direction of increasing kernel ranks.

A cover $u\dlt v$ in a finite partially ordered set $I$ is a
strict inequality with no element strictly between $u$ and $v$.
For each $u$ let $X_u$ be a projective $S$-scheme, and for each
cover let
\[
                  Z_{uv}\ \subset\ X_u\times_S X_v
\]
be an arbitrary closed subscheme. There is no assumption on either
projection, even on its image.

\begin{main}\label{main:B}
There is one bundle $E$ as in \eqref{eq:main} with the properties
on geometric fibres of Theorem~\ref{main:A}, and there are distinct
integers $0<r_u<n$, increasing under strict comparison, such that
\[
                     X_u\simeq\Quot^{P_{n-r_u}}(E).
\]
For every cover $u\dlt v$, the closed incidence $F_u\subset F_v$
on the product of these two Quot schemes corresponds to $Z_{uv}$
as a scheme. This holds over $S$ with both projections and after
arbitrary base change. Simultaneously imposing any collection of
the cover conditions gives the scheme-theoretic intersection of
their inverse images in the product. In particular, when $I$ is a chain,
imposing all covers gives the entire flag Quot scheme with
the indicated polynomials.
\end{main}

An important distinction is that the individual schemes are
prescribed before the incidences are imposed. For instance, take
a map $f:X\to Y$ and use its graph. Every quotient of the first
type then admits a unique factorization to a quotient of the
second type, and the induced map is $f$. This holds on families,
including those over local Artin rings.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\node[draw=sea,rounded corners,fill=sea!6,minimum width=2.15cm,minimum height=.82cm] (z) at (0,1.7) {$Z$};
\node (x) at (-1.55,0) {$X$};
\node (y) at (1.55,0) {$Y$};
\draw[->,thick,sea] (z)--(x);
\draw[->,thick,sea] (z)--(y);
\node[ink] at (3.08,1.7) {$\simeq$};
\node[draw=ink,rounded corners,fill=ink!5,minimum width=3.8cm,minimum height=.82cm] (q) at (6.4,1.7) {$\{F_u\subset F_v\subset E\}$};
\node (u) at (4.65,0) {$\Quot^{P_{n-r_u}}(E)$};
\node (v) at (8.15,0) {$\Quot^{P_{n-r_v}}(E)$};
\draw[->,thick,ink] (q)--(u);
\draw[->,thick,ink] (q)--(v);
\end{tikzpicture}
\caption{One cover. The isomorphism of diagrams identifies the
two coordinate projections with forgetting one of the kernels.
The scheme $Z$ may have empty fibres over either endpoint.}
\label{fig:cover}
\end{figure}

\subsection{Varying the slope}

Set $s_0=s_1=1$ and
\[
     s_{h+2}=3s_{h+1}-s_h,\qquad
     (s_h)_{h\ge0}=(1,1,2,5,13,34,\ldots).
\]
Write $a=s_h$, $b=s_{h+1}$ for a chosen $h\ge2$. Define
\begin{equation}\label{eq:Ph}
 P^{(h)}_j(z)=j\left(b\binom{z+2}{2}-a\binom{z+1}{2}\right).
\end{equation}
Thus $P^{(2)}_j=P_j$.

\begin{main}\label{main:C}
For the same integers $n,r_u$ the realizations above exist for
each $h\ge2$ with polynomial $P^{(h)}_{n-r_u}$ and an exact
sequence
\begin{equation}\label{eq:hseq}
 0\longrightarrow\pi^*A\otimes\OO(-1)\longrightarrow\pi^*B
 \longrightarrow E_h\longrightarrow0,
 \quad (\rk A,\rk B)=(an,bn).
\end{equation}
Here $A,B$ are vector bundles on $S$. On geometric fibres the
slope is $a/(b-a)$ and the splitting on every line is
\[
                 \OO_L(1)^{an}\oplus\OO_L^{(b-2a)n}.
\]
All assertions about simplicity of the source, semistability,
natural cohomology and local freeness persist. The kernels and
quotients have the corresponding splittings and presentations.
The construction for $h=2$ uses free $A,B$ as in
\eqref{eq:main}.
\end{main}

The slopes decrease from $2/3$ to $(\sqrt5-1)/2$. Indeed
$s_{h+1}/s_h$ increases from $1$ to $(3+\sqrt5)/2$ under the
map $\lambda\mapsto3-1/\lambda$. All the bundles at the different
slopes are constructed from the same pair of endomorphisms.
The affine linearity assertion in Theorem~\ref{main:A} will only
be needed at the first slope.

\subsection{Outline of the construction}

The source of the equations is a subspace problem with many
arrows. We first arrange that each prescribed scheme is the
scheme of subrepresentations of a fixed dimension vector.
For a relation, a line at one rank and a hyperplane at the
other rank test a family of bilinear equations by inclusion.
Auxiliary coordinates ensure that the images of the line have
constant rank and that the inverse images of the hyperplane
have constant codimension.

We then replace the dimension vectors by single integers. The
compressed representation consists of the three maps $1,D,C$
between two copies of the same free module $H$. Its common
endomorphisms are scalars. Every simple constituent of the pair
$D,C$ has dimension at least two, even after geometric base change.
These two properties serve different purposes. The first gives
simplicity and the second gives uniformity on the plane.

Reflection converts invariant subbundles of $H$ into subrepresentations
at equality in a dimension inequality. The linear presentation
of the bundle now gives quotients. To recover the \emph{entire}
Quot scheme we must go back from an arbitrary coherent quotient,
possibly with torsion. The key point is that the saturation of
any kernel of the specified polynomial is forced to have that
same polynomial. The resulting resolutions of the quotient and
kernel can be reconstructed by evaluation in every family.

\section{Relations with earlier work}\label{sec:related}

\subsection{Universal subrepresentation schemes}

Reineke \cite[Theorem~0.1]{Reineke} realized every projective
variety as a quiver Grassmannian for a Schurian representation
of an acyclic quiver on at most three vertices. His construction
uses a rank-one condition on columns of a matrix of monomials.
Hille \cite[Theorem~1.2 and Section~3]{Hille} used the geometry of
projective space to give a scheme-theoretic version with Kronecker
representations. The arrow count in such constructions can
depend on the presentation of the scheme. Ringel
\cite{Ringel} treats wild algebras and Auslander varieties. The
role of wildness is further studied by Lorscheid and Weist
\cite{LW}, in particular through singularities and negative Euler
characteristics. The possibility of arbitrary geometry in
quiver Grassmannians is an essential starting point here.

We need a simultaneous version with several constraints on the
realization. We use exactly three arrows, with dimension vectors
on one fixed ray. Every subrepresentation is on one side of
that ray. We retain all subrepresentations on the ray in
specified dimensions and their inclusions. These assertions
must hold after extension of scalars to rings with nilpotents.
The construction of the endomorphisms in
Section~\ref{sec:compression} is designed for these requirements.
In particular, rigidity of the endomorphism ring alone would
say very little about inclusions.

Flag varieties arise as quiver Grassmannians in natural ways,
including the degenerations studied by Cerulli Irelli, Feigin
and Reineke \cite{CFR}. Our flag problem asks to prescribe the
schemes at the different steps as well as the incidence in
their product. The use of independent coordinates on both sides
of each arrow in Section~\ref{sec:relations} allows the two
individual ranks to impose no condition from the correspondence.
All of its equations appear on nesting.

\subsection{From three arrows to the plane}

The use of reflections goes back to Bernstein, Gelfand and
Ponomarev \cite{BGP}. The categorical description of Steiner
bundles by quiver representations was developed by Jardim and
Prata \cite{JP}. See Bissinger and Farnsteiner
\cite[Section~3]{BF} for the equivalence with suitable Kronecker
representations in arbitrary characteristic, including the
case of Grassmannians. The connection of reflection with
uniformity is developed further by Bissinger \cite{Bissinger}.
For uniform Steiner bundles and families with prescribed splitting
type see Marchesi and Mir\'o-Roig \cite{MM}. The splitting
used here has only the two consecutive degrees zero and one.

There is extensive prior work on passing between stability of
sheaves and stability of linear data. The construction of King
\cite{King} provides a stability condition in terms of dimension
vectors. Karpov \cite{Karpov} compares moduli of semistable
sheaves on del Pezzo surfaces with Kronecker moduli.
\'Alvarez-C\'onsul and King \cite{AK} construct sheaf moduli
using Kronecker modules in two suitably chosen twists.
Particularly relevant is Bissinger and Farnsteiner
\cite[Proposition~6.6.2]{BF}, which gives semistability and
stability implications on the plane in the range used here.
We give a direct argument including the equality case for
every saturation. We need the resulting presentations in
families to pass from an individual sheaf to all its quotients.

Brambilla \cite{Brambilla1,Brambilla2} studies simplicity of
generic Steiner bundles and the appearance of Fibonacci bundles
in the theory of cokernel bundles. The integer recurrence in
Theorem~\ref{main:C} comes directly from reflection. Its
appearance here carries no claim of novelty. Our bundles can
belong to very special extension families, even with the stable
factors held fixed. Vojdanovski \cite{Vojdanovski} treats
natural cohomology for general Steiner bundles in characteristic
zero. We check cohomology for every member of our families
and every indicated kernel and quotient by testing a single
map of symmetric arrays. This calculation includes characteristic
two.

\subsection{Schemes of quotients and their singularities}

For the construction of Quot schemes see Grothendieck \cite{Groth}
and the account by Nitsure \cite{Nitsure}. The general question of
singularity types in moduli is central to Vakil's work \cite{Vakil}.
Related realizations include the full scheme of lines on a smooth
hypersurface \cite{Lines} and prescribed stable bundle loci on
surfaces that vary with the scheme \cite{Surfaces}. Here the
ambient surface is fixed and the object varying in the functor
is a quotient of a single bundle. No results from either of
these two realizations are needed.

The geometry of flags of quotients, also called hyperquot schemes,
has been studied extensively on curves. For recent results on
curves and the general derived theory see Monavari and Ricolfi
\cite{MR} and Monavari, Pavia and Ricolfi \cite{MPR}. The
tangent complex for the derived Quot scheme is studied by
Ciocan-Fontanine and Kapranov \cite{CFK}. The corresponding
tangent calculation for quiver Grassmannians is in Caldero and
Reineke \cite[Section~4]{CR}. We will compare the classical
tangent spaces in our construction and compute the dimensions
of the relevant extension groups. Our scheme identifications
are classical. They do not identify an arbitrary derived
enhancement of the input with a derived Quot scheme.

\section{Families of subobjects}\label{sec:conventions}

\subsection{Functor conventions}

For a finite locally free module $V$ on a scheme $T$ write
$\PP(V)$ for the bundle of lines in $V$. Thus a point with
values in a $T$-scheme is a locally direct summand of rank one
in the pullback of $V$. More generally $\Gr(e,V)$ uses
subbundles of rank $e$. A subbundle always has locally free
quotient. We suppress pullback notation on modules when the
base is clear. A full-rank subbundle is the entire bundle, and
$L^\perp\subset V^\vee$ denotes the kernel of restriction to
$L$.

The functor $\Quot^P(E)$ on $S$-schemes sends $T$ to isomorphism
classes of surjections
\[
                    E_T\twoheadrightarrow Q
               \qquad\text{on }\PP^2_T
\]
where $Q$ is of finite presentation, flat over $T$, with Hilbert
polynomial $P$ at every geometric point. Isomorphisms have to
commute with the given surjections. Thus the kernel determines
a point uniquely. Whenever the polynomials agree, two nested
kernels in flat families of quotients coincide. Indeed the
difference is the kernel of a surjection of the two quotients,
so formation of this difference commutes with passage to
fibres. It has zero Hilbert polynomial on each fibre, hence
vanishes there, and Nakayama gives the result. Kernels of
surjections between finitely presented modules are of finite
type, as needed in this application.

We use the projectivity theorem for the Quot functor with
a fixed Hilbert polynomial \cite{Groth,Nitsure}. Our universal
families can therefore be treated on noetherian schemes. Once
mutually inverse morphisms of the representing schemes have
been obtained, they give the natural identifications on all
test schemes. This allows arbitrary base changes, including
those with no flatness condition.

\subsection{Subrepresentations}

A bipartite quiver here has a finite list of sources $i$,
a disjoint list of sinks $j$, and arrows from sources to sinks.
Isolated vertices can be put in either list. Fix modules $M_v$
of finite constant ranks over $S$ and a map $f_\alpha:M_i\to M_j$
for each arrow $\alpha:i\to j$. For a vector $e$ of ranks
the subrepresentation scheme $\Gr_e(M)$ has points
\[
         N_v\subset M_v,\qquad \rk N_v=e_v,\qquad
         f_\alpha(N_i)\subset N_j .
\]
For example, for the three-arrow Kronecker quiver there is one
source $A$, one sink $B$ and a triple of maps $A\to B$. We
will also use a single vertex with two endomorphisms $D,C$ and
the scheme $\Inv_r(D,C)$ of their common invariant subbundles.

All these schemes are closed subschemes of products of
Grassmannians. For each arrow take the zero scheme of the
composite from the tautological subbundle at its tail to the
tautological quotient at its head. Likewise inclusions among
subrepresentations are imposed by setting to zero the maps
from one subbundle to the other quotient at every vertex. In
particular, these schemes represent the literal equations on
families. Their construction commutes with every base change.

We recall several elementary rules that will be useful when
recovering families from fibrewise arguments.

\begin{lem}\label{lem:pivot}
Let $f:A\to B$ be a map of vector bundles.
\begin{enumerate}
\item If every geometric fibre map is injective, $f$ is a
subbundle inclusion. The dual assertion holds for surjectivity.
\item Suppose the $(q+1)$-minors of $f$ vanish and every
geometric fibre has rank at least $q$. Then the image and
kernel are subbundles and commute with base change.
\item If a rank-$q$ subbundle contains that image, it equals
the image.
\end{enumerate}
\end{lem}

\begin{proof}
At any point a minor nonzero in the residue field is invertible
on a neighborhood after trivializing the modules. Put this
minor in the top left corner and use invertible row and column
operations to clear its rows and columns. For the second
assertion take a minor of order $q$. The remaining block has
entries given, up to a unit and sign, by larger minors, so is
zero. The first assertion is the special case of a full row
or column rank pivot. For the third apply the first assertion
to the inclusion into the proposed subbundle, using equal ranks.
\end{proof}

Fibrewise constancy of rank alone cannot replace the vanishing
of minors. Multiplication by a nonzero square-zero scalar gives
a map of free modules of rank one with zero fibre maps. When
we deduce subbundles from lower bounds for ranks, the upper
bounds will always come from equations or factorizations.

\subsection{Projective presentations over the base}

\begin{lem}\label{lem:veronese}
For a finite list of projective schemes $X_i$ over $S$ and closed
subschemes $Z_{ij}\subset X_i\times_S X_j$ one can choose
embeddings $X_i\subset\PP(V_i)$ with $V_i$ free, such that
\begin{enumerate}
\item $X_i$ is cut out by homogeneous quadrics,
\item on $X_i\times_S X_j$ the equations of $Z_{ij}$ are
bilinear in the new coordinates.
\end{enumerate}
One may take the embeddings to be Veronese embeddings of the
given presentations.
\end{lem}

\begin{proof}
Take finite lists of homogeneous equations for each scheme
and bihomogeneous equations for each relation in the original
ambient spaces. To see the latter assertion one can use the
Segre embedding of each ambient product, take homogeneous
equations for the image of the closed subscheme there and
restrict them to the product. Existence of finite homogeneous
lists follows from the description of ideal sheaves on projective
space, or by generation in sufficiently positive twists
\cite[Chapter~II]{Hartshorne}. A constant equation is allowed.

Choose $e_i\ge1$ at least every degree that occurs in the
$i$th variables. Multiply each equation by all monomials needed
to raise its degrees to $e_i$ in the variables concerned. The
sheaf of ideals is unchanged. On each standard affine chart the
power of the distinguished coordinate is available as a
multiplier, and is a unit after trivialization. On a product one
uses both distinguished coordinates.

Pass to the Veronese coordinates of degrees $e_i$. Each relation
has become bilinear, and each equation on one factor has become
linear. Replace each such linear equation by its products with
all new coordinates. The same chart argument applies. The
equations of each Veronese embedding are generated by quadratic
exchanges of factors. Indeed a monomial in the new variables
is a grouping of old factors into packets of size $e_i$.
Permutations of the old factors are generated by transpositions,
each affecting at most two packets. Hence all monomials with
the same old product agree modulo the exchanges. Different old
monomials are linearly independent over $R$. This proves the
ideal assertion over a ring and completes the proof.
\end{proof}

When the original schemes are already given by quadrics and the
relations by bilinear equations we use those coordinates directly.
The assertion of the lemma concerns scheme structures. Replacing
a list of powers by their radicals, for example, would change
the problem.

\section{Realizing relations by inclusion}\label{sec:relations}

In this section we work with the data of Theorem~\ref{main:B}
after applying Lemma~\ref{lem:veronese}. For a vertex $i$ of
the poset we write $V_i$ for the coordinate module. It has
rank $d_i\ge1$. For each cover $i\dlt j$ choose maps
\[
           M_{ij,l}:V_i\to V_j^\vee,\qquad 1\le l\le m_{ij},
\]
so that $Z_{ij}$ is cut out in $X_i\times_S X_j$ by
\begin{equation}\label{eq:bilin}
                        (M_{ij,l}x)(y)=0 .
\end{equation}
The list can be empty. We first give two elementary constructions.

\subsection{A single point as a line and a hyperplane}

Let $V=R^d$ and let $X\subset\PP(V)$ be defined by quadrics.
Use a source $V$ and sink $V^\vee$ with subbundle dimensions
$1,d-1$. Giving the subbundles amounts to giving lines
$L_x,L_y\subset V$ by taking $L_x$ at the source and
$L_y^\perp$ at the sink. Use arrows $V\to V^\vee$ with
bilinear equations
\begin{equation}\label{eq:diag}
                  x_i y_j-x_j y_i=0,\qquad i<j.
\end{equation}
For each quadric $q(x)=\sum_{i\le j} c_{ij}x_i x_j$ add an
arrow with equation $\sum_{i\le j} c_{ij}x_i y_j=0$.

\begin{lem}\label{lem:line}
The subrepresentation functor just described is $X$. Its
tautological source is $\OO_X(-1)$ and its sink is the
annihilator of that line.
\end{lem}

\begin{proof}
Locally choose generators and arrange $x_i=1$ for some $i$.
Then $y_j=x_j y_i$ for all $j$. The entries of $y$ generate the
unit ideal, so $y_i$ is a unit. On identifying the lines, the
remaining equations are exactly $q(x)=0$. All steps commute
with changes of generators. In particular there is no
polarization by division by two.
\end{proof}

\subsection{A constant rank construction in both directions}

For each poset vertex introduce a source and a sink
\begin{align}
 A_i&=V_i\oplus A_i^+,
 & A_i^+&=\bigoplus_{i\dlt j}\ (V_j^\vee)^{m_{ij}},
 \label{eq:Aplus}\\
 B_j&=V_j^\vee\oplus B_j^+,
 & B_j^+&=\bigoplus_{i\dlt j}\ V_i^{m_{ij}}.
 \label{eq:Bplus}
\end{align}
For a cover $i\dlt j$ the $l$th arrow
$f_{ij,l}:A_i\to B_j$ sends $(x,s)$ to
\begin{equation}\label{eq:double}
      \left(M_{ij,l}x+s_{ij,l},\ \iota_{ij,l}x\right).
\end{equation}
Here $s_{ij,l}$ is the corresponding coordinate in $A_i^+$,
and $\iota_{ij,l}$ includes a copy of $V_i$ in $B_j^+$.
There are also diagonal arrows from $A_i$ to $B_i$ obtained
from Lemma~\ref{lem:line} by using only the first summands.
The other arrows used below will be projections and inclusions.

If $L\subset V_i$ is a line, let
\[
       J_{ij}(L)=\sum_{l=1}^{m_{ij}} f_{ij,l}(L)
                         \ \subset B_j .
\]
If $L'\subset V_j$ is another line, put
\[
       K_{ij}(L')=\bigcap_{l=1}^{m_{ij}}
                f_{ij,l}^{-1}\big((L')^\perp\oplus B_j^+\big)
                         \ \subset A_i .
\]

\begin{lem}\label{lem:double}
$J_{ij}(L)$ is a subbundle of rank $m_{ij}$ and $K_{ij}(L')$
is a subbundle of codimension $m_{ij}$. The assignments commute
with every base change. Each of the conditions
\[
      L\subset K_{ij}(L'),\qquad
      J_{ij}(L)\subset (L')^\perp\oplus B_j^+
\]
is equivalent on families to \eqref{eq:bilin} on the two lines.
\end{lem}

\begin{proof}
Project the sum of the $m_{ij}$ copies of $L$ under the arrows
to their private copies of $V_i$ in $B_j^+$. The result is the
direct sum of the line inclusions. Dually the map
$A_i\to ((L')^\vee)^{m_{ij}}$ giving the intersection kernel
is onto already on the private copies of $V_j^\vee$ in $A_i^+$.
The two claims follow from these splittings. On $L\subset V_i$
all coordinates $s_{ij,l}$ vanish, and evaluation against $L'$
ignores the second summand of $B_j$. Thus both tests impose the
specified equations.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\node[ink] at (-1.6,1.7) {source $A_i$};
\node[ink] at (5.4,1.7) {sink $B_j$};
\node[draw,fill=sea!7,minimum width=2.35cm,minimum height=.82cm] (x) at (-1.6,.8) {$V_i$};
\node[draw,fill=ink!5,minimum width=2.35cm,minimum height=.82cm] (s) at (-1.6,-.8) {$V_j^\vee$};
\node[draw,fill=sea!7,minimum width=2.35cm,minimum height=.82cm] (z) at (5.4,.8) {$V_j^\vee$};
\node[draw,fill=ink!5,minimum width=2.35cm,minimum height=.82cm] (t) at (5.4,-.8) {$V_i$};
\draw[->,thick,sea] (x.east)--node[above]{$M_{ij,l}$}(z.west);
\draw[->,thick,ink] (x.east)--node[pos=.73,below]{$1$}(t.west);
\draw[->,thick,ink] (s.east)--node[pos=.24,below]{$1$}(z.west);
\end{tikzpicture}
\caption{One arrow for a prescribed bilinear equation. Each
lower box belongs only to this arrow. The two identity maps
keep both ranks constant even when the form is zero.}
\label{fig:double}
\end{figure}

\subsection{One dimension vector for each position in the order}

Add a sink $T_i=A_i^+$ with the projection $A_i\to T_i$ and a
source $U_i=B_i^+$ with the inclusion $U_i\to B_i$. Finally
add an isolated source $R_i=R$ at each $i$. These last vertices
ensure that different poset elements give distinct dimension
vectors. Zero spaces may be omitted.

At position $k\in I$ define the ranks by the following rules.
We display the intended subspaces to specify their ranks and
then prove that these are forced. In the table $L\subset V_k$
is the line of the point of $X_k$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Vertex & Condition & Prescribed subbundle\\
\midrule
$A_i$ & $i=k$ & $L$\\
      & $i\dlt k$ & $K_{ik}(L)$\\
      & $i<k$, not a cover & $A_i$\\
      & $i\nleq k$ & $0$\\
\midrule
$B_i$ & $i=k$ & $L^\perp\oplus B_i^+$\\
      & $k\dlt i$ & $J_{ki}(L)$\\
      & $k<i$, not a cover & $0$\\
      & $k\nleq i$ & $B_i$\\
\midrule
$T_i$ & $i<k$ & $T_i$\\
$U_i,R_i$ & $i\le k$ & $U_i,R_i$ respectively\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows all other choices are zero. Denote this
dimension vector by $e(k)$ and the whole representation by $M$.

\begin{prop}\label{prop:relations}
There are natural isomorphisms $\Gr_{e(k)}(M)\simeq X_k$.
The vectors $e(k)$ are distinct and componentwise increase
along the order. On a cover $k\dlt l$ the inclusion of the
first subrepresentation in the second cuts out exactly $Z_{kl}$.
\end{prop}

\begin{proof}
At $k$ the projection to $T_k$ forces the line to lie in $V_k$.
The inclusion from $U_k$ forces the hyperplane to contain $B_k^+$.
Thus the diagonal arrows give precisely the system in
Lemma~\ref{lem:line}. At every other $i$ the diagonal arrows
are automatic, since either $A_i$ has selected rank zero or
$B_i$ has selected full rank. The same check shows that the
auxiliary arrows impose no further conditions.

A cover arrow $A_i\to B_j$ can impose a condition only if
$i\le k\le j$, so $k=i$ or $k=j$. In the former case the
selected subbundle of $B_j$ contains $J_{ij}(L)$ and has the
same rank. In the latter the selected subbundle of $A_i$ is
contained in $K_{ij}(L)$ and has its rank. Each is forced
by Lemmas~\ref{lem:pivot} and \ref{lem:double}. These choices
also satisfy all arrows. This proves the individual assertions
as identities of functors.

Take $k\dlt l$. In comparing the sources $A_i$, there can be
a nontrivial containment test only when $i\le k$ and $i\dlt l$,
which forces $i=k$. Indeed, for $i<k$ the selected upper space
is full. Dually the only nontrivial test for sinks $B_j$ is
at $j=l$. These two tests are exactly the two conditions in
Lemma~\ref{lem:double}. All auxiliary choices are nested.
The dimensions allow containment even if the actual lines
violate the equations, since
\[
         \rk A_k-m_{kl}\ge1,\qquad \rk B_l-1\ge m_{kl}
\]
by \eqref{eq:Aplus} and \eqref{eq:Bplus}. Thus the vectors
increase. The selected ranks on the isolated sources record
the principal ideal of $k$, so distinguish the vertices.
\end{proof}

The use of covers in this proof is essential to the rank
assignment. For a pair $i<j$ with other elements strictly
between them, prescribing the relation independently could
conflict with transitivity of containment. We will use a
different poset when we want to impose many unrelated tests.

\section{Two operators for all dimension vectors}\label{sec:compression}

The constructions so far use an arbitrary number of arrows.
We pass to a pair of operators in a way that retains inclusions,
forces scalar endomorphisms and controls geometric composition
factors. This last condition will be used after taking
subquotients.

\subsection{The block construction}

Let $M$ be any bipartite representation in finite free $R$-modules.
Omit vertices of rank zero. Number the vertices $1,\ldots,q$
and assume $q\ge1$. Put $d_i=\rk M_i$. Choose distinct integers
$w_i\ge2$ so that the map
\begin{equation}\label{eq:weights}
           e\longmapsto r(e)=\sum_i w_i e_i
            \quad (0\le e_i\le d_i)
\end{equation}
is injective, and $w_iw_j$ is at least the number of arrows
from $i$ to $j$ for every source and sink. For example take
$w_i=L^i$ where $L\ge2$ exceeds all $d_i$ and all arrow counts.
A variant for a single rank will have much smaller size.

Define
\[
       H_i=R^{w_i}\otimes M_i,\qquad H_0'=\bigoplus_i H_i,
       \qquad H=H_0'\oplus R^t,\qquad n=\rk H,
\]
where $t$ is even, $t\ge\rk H_0'$ and $t$ exceeds every rank
$r(e)$ of interest. We may take it strictly greater than
$\rk H_0'$. Order the sinks before the sources.
Fix a coordinate surjection $Z:R^t\to H_0'$.

On a space of dimension $s$ write $J_s e_i=e_{i-1}$, with
$J_s e_1=0$, and put $B_s=e_s e_1^{\tr}$. In the last block
take $P$ to be the companion matrix of
\[
                         g(z)=(z^2-z+1)^{t/2},
\]
using the cyclic basis with $Pe_i=e_{i+1}$ for $i<t$.
The first operator $D$ is block diagonal, with blocks
\[
 \begin{cases}
 (1+J_{w_i})\otimes 1_{M_i} & \text{at a sink},\\
 J_{w_i}\otimes 1_{M_i} & \text{at a source},\\
 P&\text{on }R^t.
 \end{cases}
\]
For each source $i$ and sink $j$, put all arrow maps
$M_i\to M_j$ in different entries of a $w_j$ by $w_i$ block
matrix $\Phi_{ji}$, filling unused entries with zero.
Let $\Phi$ be the combined map from the source sum to the
sink sum. Use the second operator
\begin{equation}\label{eq:operators}
 C=\begin{pmatrix}
 C_{\rm sink}&\Phi&Z_{\rm sink}\\
 0&C_{\rm source}&Z_{\rm source}\\
 0&0&e_1 e_t^{\tr}
 \end{pmatrix},\qquad
 C_{\rm side}=\bigoplus_{i\ {\rm on\ that\ side}} B_{w_i}\otimes 1_{M_i}.
\end{equation}
Here the two $Z$ blocks are the components of $Z$.
All these choices are integral except for entries supplied by
the original arrows. In particular no choice of a list of
distinct scalars in the ground field is needed.

\subsection{Extracting all diagonal matrix units}

\begin{lem}\label{lem:units}
The algebra generated by $1,D,C$ contains the projections to
all the $H_i$ and to $R^t$. On $H_i$ it contains, supported in
that block, every matrix unit on $R^{w_i}$ tensored with the
identity on $M_i$. On $R^t$ it contains all matrix units.
\end{lem}

\begin{proof}
Let $w=\max_i w_i$. The polynomials
$z^w,(z-1)^w,g(z)$ are pairwise comaximal in $\ZZ[z]$.
Indeed $z$ and $z-1$ differ by a unit, and the quadratic
has value one at both zero and one. Positive powers of
comaximal ideals are still comaximal by the binomial theorem.
The Chinese remainder idempotents evaluated at $D$ project
onto the two sides and the last block. Compressing $C$ with
each of these idempotents kills its off-diagonal blocks.

On one side we now have the simultaneous matrices $J_s$ and
$B_s$, with identity on each multiplicity module, by subtracting
the identity from $D$ on the sink side. For the largest remaining
length $s$, the product $J^{s-1}B$ vanishes on the shorter
blocks and gives $E_{11}$ at that length. From this unit we
obtain $B E_{11}=E_{s1}$ and then
\[
                     J^{s-i}E_{s1}J^{j-1}=E_{ij}.
\]
Their diagonal sum isolates the length. Subtract this projection
and repeat on the other lengths. Distinctness on each side
ensures each isolated length corresponds to a single vertex.

On the last block the columns $P^i e_1$ for $0\le i<t$ are
the coordinate basis. The rows $e_t^{\tr}P^j$ for $0\le j<t$
have their first nonzero entry equal to one at position $t-j$,
so are a basis as well. All their outer products occur as
$P^i(e_1e_t^{\tr})P^j$. This proves the last assertion.
\end{proof}

\subsection{Invariant subbundles}

\begin{prop}\label{prop:pair}
For every $e$ with $r(e)<t$ there is a natural isomorphism
\[
                     \Gr_e(M)\simeq\Inv_{r(e)}(D,C).
\]
These isomorphisms preserve and reflect inclusion, also over
nonreduced bases.
\end{prop}

\begin{proof}
On any test scheme let $N$ be a common invariant subbundle of
the prescribed rank. The projections of Lemma~\ref{lem:units}
split $N$ and its quotient in $H$. In particular each projected
piece is a subbundle of the corresponding block. On the last
block the full matrix units identify it as copies of a
subbundle of a line. Its rank at any point is zero or $t$.
The bound on $r(e)$ forces zero.

On $H_i$ the matrix units similarly give
$\OO^{w_i}\otimes N_i$ for a subbundle $N_i\subset M_i$.
Indeed each $E_{jj}$ picks out a copy inside $M_i$, and
the $E_{jk}$ and $E_{kj}$ identify the two selected submodules
by the identity in the two copies of $M_i$. Equation
\eqref{eq:weights} forces the rank of $N_i$ to be $e_i$
at every point. Invariance under the off-diagonal part of $C$
is now exactly the condition that every arrow carry $N_i$
into the corresponding $N_j$. The entries were placed separately,
so none of these conditions can cancel.

Conversely, the direct sum of the prescribed copies of any
subrepresentation, with zero in the last block, is invariant.
The two operations are inverse on the actual subbundles. This
also proves the assertion about inclusions.
\end{proof}

\begin{prop}\label{prop:scalar}
The simultaneous centralizer of $D,C$ is the algebra of scalars
after every base change. On any geometric fibre the pair has
a filtration with simple factors independent of the original
arrows, all of dimensions at least two.
\end{prop}

\begin{proof}
A commuting endomorphism preserves every block. Its restriction
to the last block is scalar by Lemma~\ref{lem:units}.
If that scalar is $\lambda$, commutation with $C$ forces the
restriction $T$ to $H_0'$ to satisfy $TZ=\lambda Z$. The
coordinate surjection gives $T=\lambda$. This proof works
over any ring of coefficients and hence also sheafwise.

Over an algebraically closed field, filter by sinks, then all
original vertices, then the last block. The successive layers
are direct sums of the diagonal pairs in \eqref{eq:operators}
with their corresponding $D$ blocks. Each copy of size $w_i$
is simple since the generated algebra contains all its matrix
units. The last copy of size $t$ is simple for the same reason.
The multiplicities are $d_i$ and one, respectively. In
particular every invariant subquotient has all its composition
factors on this list, by Jordan--H\"older.
\end{proof}

The last block gives a convenient separation of requirements.
Making $t$ large excludes it from every selected subbundle.
Making $Z$ onto forces a common scalar on the blocks that
remain. A direct sum of independent pairs would in general
lose this last property.

\section{A smaller construction for one scheme}\label{sec:small}

The weights in \eqref{eq:weights} keep all possible dimension
vectors separate. For a single projective scheme it suffices to
isolate one particular dimension vector. This permits the
quadratic size bound of Theorem~\ref{main:A}.

\subsection{Columns and a symmetric matrix}

Suppose that $X\subset\PP^{d-1}_S$ is defined by $c$ quadrics
$q_\alpha(x)$ with coordinates indexed from $1$ to $d$.
Let $W$ be the module of symmetric $d$ by $d$ matrices, with
independent entries $y_{ij}$ for $i\le j$. Let $V=R^d\oplus R$.
Use $d+c$ arrows $W\to V$. The first $d$ take the respective
columns of the matrix and put zero in the last coordinate.
For the remaining $c$ arrows the only nonzero coordinate allowed
is the last one. For
\[
                   q_\alpha(x)=\sum_{i\le j}c_{\alpha,ij}x_i x_j
\]
that coordinate is $\sum_{i\le j}c_{\alpha,ij}y_{ij}$.

\begin{lem}\label{lem:columns}
The scheme of lines $M\subset W$, $L\subset V$ with the images
of $M$ in $L$ is $X$. Writing the tautological line on $X$ as
$\LL=\OO_X(-1)$, one has $L\simeq\LL$ and
$M\simeq\LL^{\otimes2}$.
\end{lem}

\begin{proof}
The assignments $x\mapsto(x,0)$ and $x\mapsto xx^{\tr}$ give
the two lines and satisfy the equations. If a coordinate of
$x$ is a unit then its square is a unit, so both lines are
subbundles.

Conversely choose locally a generator $Y$ of $M$ with some
entry a unit. Its corresponding column generates $L$ since
it lies in $L$ and has a unit coordinate. Thus $L$ lies in
the first summand. Normalize its generator $x$ so that
$x_i=1$. Every column is a scalar multiple of $x$, with
scalar $y_{ij}$ in column $j$. Symmetry gives
$y_{ij}=y_{ji}=x_j y_{ii}$. Hence $Y=y_{ii}xx^{\tr}$, where
$y_{ii}$ is a unit since $Y$ has a unit entry. The last
coordinates of the other arrows must vanish. They impose
precisely the given quadrics. The calculation also gives the
transition functions of both lines.
\end{proof}

\subsection{Two lengths and one rank}

Choose the smallest odd $m\ge3$ with $2m\ge d+c$. Use the
construction of Section~\ref{sec:compression} with length $m$
at $V$ and length two at $W$. Thus
\[
           N=m(d+1)+d(d+1),\qquad
           r=m+2,\qquad n=N+t ,
\]
where $t$ is the smallest even integer at least $N$ and greater
than $r$. In fact $N>r$ for $d\ge1$. The arrow block in $C$
has $m$ rows and two columns of arrows.

For the invariant rank $r$ the equality to check is
\[
                          m b'+2a'=m+2.
\]
It has the unique nonnegative integer solution $b'=a'=1$.
Indeed $b'$ must be odd, and $b'\ge3$ is too large. This
is the only use of injectivity of the rank function needed
in Proposition~\ref{prop:pair}. The extraction of matrix units
and the scalar centralizer proof apply without change. We have
proved the following result.

\begin{prop}\label{prop:small}
For the pair just constructed $\Inv_r(D,C)\simeq X$, and
\[
                       n=O\big(d(d+c)\big).
\]
With the indicated choices, all entries are affine linear
in the coefficients of the quadrics over $\ZZ$. On the
invariant-subspace scheme the rank-$r$ invariant bundle is
\begin{equation}\label{eq:taut}
                   \LL^{\oplus m}\oplus
                    (\LL^{\otimes2})^{\oplus2}.
\end{equation}
The geometric composition factors of the pair are fixed by
$d,c$ and the ground field.
\end{prop}

For clarity the affine linearity is an assertion about matrix
entries, including the constant part. The only entries involving
the quadrics occur in their respective arrow positions. The
companion matrix, projections used in the proof, and frame
are independent of the coefficients. In particular the same
construction can be carried out once over the polynomial ring
of universal coefficients.

\begin{ex}\label{ex:one}
Take $d=c=1$ with quadric $s x^2$. Then $m=3$, $N=t=8$,
$n=16$ and $r=5$. The arrow block uses the column $(1,0)^{\tr}$
and $(0,s)^{\tr}$ in two of its six positions. Since $W$
has rank one, the only possible $M$ is $W$ and the first
column forces $L$ to be the first coordinate line in $V$.
The condition on the other column is $s=0$ as an equation
of schemes. Thus the invariant scheme is the closed subscheme
$V(s)$ of the base, even if $s$ is a zero divisor.
\end{ex}

One can contrast this example with a construction using a
different pair of scalar eigenvalues for every arrow. Even
on a base with many scalar units such a choice would have to
survive specializations in which their differences cease to
be units. The two lengths and the integral companion matrix
avoid this issue.

\section{Reflection at equality}\label{sec:reflection}

Let $M=(A,B,u)$ denote three maps $u_i:A\to B$, with indices
$1,2,3$. A morphism to $(A',B',u')$ is a pair $(f,g)$ with
$g u_i=u'_i f$ for all $i$. We use both the column and the
row of a triple,
\[
 c_u:A\longrightarrow B^{\oplus3},\quad x\longmapsto(u_i x)_i,
 \qquad
 p_u:A^{\oplus3}\longrightarrow B,\quad
       (x_i)\longmapsto\sum_i u_i x_i .
\]

\subsection{The two operations}

Suppose $c_u$ is a subbundle inclusion. Its reflection
$\mathcal R M$ has source $B$ and target $B^{\oplus3}/c_u(A)$.
Its arrows $v_i$ are the coordinate inclusions followed by the
quotient map. Thus $p_v$ is the quotient map. For a triple
$v$ with surjective row, the inverse operation takes the kernel
of that row as source, the old source as target, and the three
coordinate projections as arrows.

\begin{lem}\label{lem:equiv}
These operations are mutually inverse up to canonical isomorphism,
including on morphisms. They commute with base change. Reflection
preserves short exact sequences of triples in which all three
columns are subbundle inclusions.
\end{lem}

\begin{proof}
The kernel of $p_v$ in the reflected presentation is canonically
$c_u(A)$ with its coordinate projections. Starting from a
surjection, the cokernel of its kernel inclusion is the original
target. A commuting pair of maps induces a map of the two
cokernels, and conversely a commuting pair on the reflected
objects induces the map on the kernels. The natural isomorphisms
respect these maps. The kernel and cokernel sequences are
locally split as sequences of bundles, so base change preserves
them. For a short exact sequence the diagram of columns has
exact rows before and after applying three copies to the targets.
The snake lemma gives the short exact sequence of cokernels.
\end{proof}

\subsection{The dimension inequality}

On a geometric fibre say that a triple satisfies the inequality
of ratio $\lambda>0$ if every subrepresentation $(A',B')$
satisfies
\begin{equation}\label{eq:exp}
                        \dim B'\ge\lambda\dim A'.
\end{equation}
We will take $\lambda$ to equal the total target dimension
divided by the total source dimension. The condition can be
checked on minimal targets $\sum_i u_i(A')$. For a fixed target
the largest possible source is
$c_u^{-1}((B')^{\oplus3})$. An equality subrepresentation must
use both the minimal target and the largest possible source.
In particular, the column of $u$ is injective since its kernel
would give a subrepresentation with zero target.

If $(A',B')$ is an equality subrepresentation, the same
inequality holds on this subrepresentation and on its quotient.
For the quotient apply \eqref{eq:exp} to inverse images and
subtract the equality. This also proves that an extension of
two triples satisfying the inequality satisfies it, by considering
intersection with the first and projection to the second.

\begin{prop}\label{prop:reflection}
Suppose $M$ satisfies \eqref{eq:exp} on every geometric fibre
and $\lambda>1/3$. Then $\mathcal R M$ satisfies it with ratio
$\lambda'=3-1/\lambda$. For integers $u_0,v_0$ with
$v_0=\lambda u_0$, there is a natural isomorphism
\begin{equation}\label{eq:Grreflect}
     \Gr_{(u_0,v_0)}(M)
             \simeq\Gr_{(v_0,3v_0-u_0)}(\mathcal R M).
\end{equation}
It preserves and reflects inclusions among equality
subrepresentations, including in families.
\end{prop}

\begin{proof}
Work first on a geometric fibre. Given $B'\subset B$ of
dimension $v$, put
\[
                 A'=c_u^{-1}((B')^{\oplus3}),\qquad
                 u'=\dim A' .
\]
The minimal target of $B'$ in the reflected triple has
dimension
\begin{equation}\label{eq:dimref}
                  3v-u'\ \ge\ (3-1/\lambda)v .
\end{equation}
Indeed the kernel of the restricted row is exactly $c_u(A')$.
Equality in the reflected inequality requires equality in
\eqref{eq:dimref} and use of this minimal target. Conversely,
if $(A',B')$ is given at equality then $A'$ is the entire
inverse image, and the same computation gives the reflected
equality.

Now let $(A',B')$ be a family on the left of
\eqref{eq:Grreflect}. The map $A'\to (B')^{\oplus3}$ is a
subbundle inclusion by Lemma~\ref{lem:pivot}. Its cokernel
maps to the full reflected target. On every geometric fibre
this last map is injective by maximality of $A'$. Thus it is
a subbundle inclusion and gives the desired family.

In the other direction a family $(B',D')$ in the reflected
triple gives a surjection
\[
                         (B')^{\oplus3}\twoheadrightarrow D'
\]
by fibrewise minimality. Its kernel maps into the original
source $A=\ker p_v$, where $v$ here denotes the reflected
arrows. This map is a subbundle inclusion by fibrewise
injectivity. The projections give the subrepresentation over
the entire base. Both operations are inverses by the short
exact sequence just used, whose kernel and cokernel commute
with base change. Applying the same maps to nested families
proves both directions of the inclusion assertion.
\end{proof}

In this proof maximality on fibres was used to prove that a
map of vector bundles is injective on fibres. We did not
assume that an intersection of two subbundles is itself a
subbundle over the test scheme.

\subsection{Iteration from an endomorphism pair}

Begin with
\[
              M_0=(H,H,(1,D,C)),\qquad M_h=\mathcal R^h M_0 .
\]
The identity gives ratio one on every fibre. For dimensions
$(r,r)$ the first arrow identifies the two selected subbundles
by Lemma~\ref{lem:pivot}, and the remaining arrows impose
invariance. Inductively $M_h$ has dimensions
$(s_h n,s_{h+1}n)$ and ratio $s_{h+1}/s_h$. The column is
always a subbundle inclusion, so the iteration is defined.
Writing its source and target as $A_h,B_h$ we have
\begin{equation}\label{eq:recur}
 A_{h+1}=B_h,\qquad
 0\longrightarrow A_h\longrightarrow B_h^{\oplus3}
                \longrightarrow B_{h+1}\longrightarrow0 .
\end{equation}
We obtain simultaneously for all $0\le r\le n$
\begin{equation}\label{eq:allr}
         \Inv_r(D,C)\ \simeq\
                \Gr_{(s_h r,s_{h+1}r)}(M_h).
\end{equation}
By exactness the quotient representation corresponding to
$N\subset H$ is the $h$th reflection of the triple of $H/N$.
The subrepresentation itself is the $h$th reflection of $N$.
These assertions hold for any invariant family. The
endomorphism algebra of the triple is the simultaneous
centralizer of $D,C$, by the identity arrow at $h=0$ and
Lemma~\ref{lem:equiv}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\foreach \x/\s/\r in {0/{(1,1)}/{1},3/{(1,2)}/{2},6/{(2,5)}/{5/2},9/{(5,13)}/{13/5}}{
 \node[draw=ink,rounded corners,fill=ink!4,minimum width=1.75cm,minimum height=.8cm] at (\x,0) {$\s$};
 \node[sea] at (\x,-.95) {$\r$};
}
\foreach \x in {0,3,6}{
 \draw[thick,->,ink] (\x+.95,0)--(\x+2.05,0);
}
\draw[sea,thick] (5,-1.6)--(10,-1.6);
\node[sea,below] at (7.5,-1.6) {uniform bundles};
\node[anchor=east,ink] at (-1,-.95) {ratio};
\end{tikzpicture}
\caption{Reflection of equality dimension vectors, divided by
the original invariant rank. The ratio increases at each step.
From the third box onward the plane construction has the
uniformity needed here.}
\label{fig:reflect}
\end{figure}

\section{Two independent combinations}\label{sec:independence}

We now impose one hypothesis on the original pair over a
geometric point. As a module for the free algebra on two
generators, $H$ has no one-dimensional composition factor.
It suffices to impose this on $H$, since it passes to every
invariant subquotient. Proposition~\ref{prop:scalar} gives
the hypothesis for both constructions above.

\subsection{The first two steps explicitly}

In the first reflection identify $H^{\oplus3}/c_{M_0}(H)$
with $U=H\oplus H$ by
\[
                [x,y,z]\longmapsto(y-Dx,z-Cx).
\]
The arrows $a_i:H\to U$ are
\begin{equation}\label{eq:arrows}
           a_1=\binom{-D}{-C},\qquad
           a_2=\binom{1}{0},\qquad
           a_3=\binom{0}{1}.
\end{equation}
In particular the images of $a_2$ and $a_3$ are complementary.
The next target is
\[
          B_2=U^{\oplus3}/\{(a_1x,a_2x,a_3x):x\in H\}.
\]
Write a tuple in $U^{\oplus3}$ as
$((v_1,w_1),(v_2,w_2),(v_3,w_3))$. Subtract the column of
$v_2$ to set $v_2=0$. The five remaining entries are
\[
                (v_1+Dv_2,\ w_1+Cv_2,\ w_2,\ v_3,\ w_3-v_2).
\]
This identifies $B_2$ with $H^{\oplus5}$ and gives
\begin{equation}\label{eq:bexplicit}
\begin{aligned}
 b_1(v,w)&=(v,w,0,0,0),\\
 b_2(v,w)&=(Dv,Cv,w,0,-v),\\
 b_3(v,w)&=(0,0,0,v,w).
\end{aligned}
\end{equation}
In particular the first two reflections require no
multiplication of two variable entries. Formula
\eqref{eq:bexplicit} explains the affine linearity in
Theorem~\ref{main:A}.

\subsection{Uniformity of the pencils}

For a triple $u$ and a coefficient vector $\alpha$ write
$u(\alpha)=\sum_i\alpha_i u_i$. The following property will
be used twice, once for bundles and once for alternating
forms.

\begin{prop}\label{prop:pencils}
Over a geometric point, every nonzero combination of the
arrows of $M_1$ is injective. For every $h\ge2$ and any
two independent coefficient vectors $\alpha,\beta$, the map
\begin{equation}\label{eq:pencil}
  A_h\oplus A_h\longrightarrow B_h,\qquad
  (x,y)\longmapsto u(\alpha)x+u(\beta)y
\end{equation}
is injective for the arrows of $M_h$. The same holds for
the triples made from all invariant subquotients of $H$.
\end{prop}

\begin{proof}
By \eqref{eq:arrows}, if a nonzero vector $v$ is killed by
$a(\alpha)$ then $\alpha_1$ cannot vanish. Consequently
$Dv=(\alpha_2/\alpha_1)v$ and $Cv=(\alpha_3/\alpha_1)v$.
This would give a one-dimensional submodule.

For the induction let $u:A\to B$ be a triple whose every
nonzero combination is injective. Its reflection has target
$B^{\oplus3}/c_u(A)$. Let $L$ be the plane spanned by
$\alpha,\beta$ in the coefficient space. The map in
\eqref{eq:pencil} for the reflection is the restriction of
the quotient map to $L\otimes B$ in the specified basis.
If $c_u(x)\in L\otimes B$, apply a nonzero linear functional
annihilating $L$. This gives a nonzero combination of the
$u_i$ killing $x$, whence $x=0$. In particular the stronger
property at the next step implies the hypothesis for another
step. The argument applies to any invariant subquotient by
the composition-factor condition.
\end{proof}

The first step uses the absence of common eigenlines, but its
application on every quotient really uses the stronger hypothesis
on composition factors. A common eigenline can occur on a
quotient without lifting to one on the original space.

\subsection{The full determinantal scheme}

Fix $h\ge2$ and $0<r<n$, and again write $a=s_h$, $b=s_{h+1}$.
On $\Gr(ar,A_h)$ let $V$ be the tautological subbundle. The
row of $M_h$ defines
\begin{equation}\label{eq:deter}
                    V^{\oplus3}\longrightarrow B_h .
\end{equation}
Let $D_{h,r}$ be the closed subscheme defined by its
$(br+1)$-minors, using the zero ideal if the size is too
large.

\begin{cor}\label{cor:det}
The schemes $D_{h,r}$ and $\Inv_r(D,C)$ are naturally
isomorphic over $S$. The image of \eqref{eq:deter} on
$D_{h,r}$ is a subbundle of rank $br$. The result holds
simultaneously for all ranks, with source inclusion alone
sufficient to test inclusion of subrepresentations.
\end{cor}

\begin{proof}
The image dimension at any geometric point of the ambient
Grassmannian is at least $(b/a)ar=br$. On $D_{h,r}$ the
minors give the other inequality scheme-theoretically.
Lemma~\ref{lem:pivot} gives the image subbundle. It is the
unique possible target of an equality subrepresentation, and
its construction commutes with base change. Conversely
a target of rank $br$ gives a factorization, so all the
required minors vanish. This identifies the scheme with the
right hand side of \eqref{eq:allr}. Images of nested source
bundles are nested under the same row.
\end{proof}

For $h=2$ this uses three concrete $5n$ by $2n$ matrices.
Each pair of independent combinations has joint rank $4n$.
Nevertheless the subscheme of $2r$-planes whose three images
span at most $5r$ dimensions can be any projective scheme
over the base, by Proposition~\ref{prop:small}. The lower
bound holds for every plane of the prescribed dimension,
including those outside the selected locus.

\section{The bundles and their cohomology}\label{sec:cohom}

Let $u$ be the triple of $M_h$, $h\ge2$, or the corresponding
triple for an invariant subquotient. We assume the geometric
composition-factor condition of Section~\ref{sec:independence}.
Define $E_h$ by
\begin{equation}\label{eq:steiner}
 0\longrightarrow A_h\otimes\OO(-1)
       \xto{\sum_i x_i u_i}
 B_h\otimes\OO\longrightarrow E_h\longrightarrow0 .
\end{equation}
Here and below $A_h$ and $B_h$ in tensor products on the plane
denote their pullbacks. We write $E_h(N)$ if the triple is
formed from an invariant subquotient $N$.

\subsection{Exactness and splitting on lines}

The left map of \eqref{eq:steiner} is injective on every
geometric fibre over every point of the plane by
Proposition~\ref{prop:pencils}. Thus it is a subbundle
inclusion on the whole plane. We use the term Steiner bundle
for the cokernel of such a linear presentation. A short exact
sequence of invariant subquotients gives a short exact sequence
of Steiner bundles, by Lemma~\ref{lem:equiv} and the snake
lemma on their presentations. These operations are compatible
with base change.

Let $N$ have rank $j$. The bundle $E_h(N)$ has rank $(b-a)j$,
first Chern class of degree $aj$ on the fibres, and Hilbert
polynomial $P^{(h)}_j$. For a geometric line write its
coordinates as $x_i=\alpha_i z_0+\beta_i z_1$. The two image
spaces under the coefficient maps in \eqref{eq:pencil} are
independent. Choose a complementary space in the target.
The restriction of \eqref{eq:steiner} is a direct sum of
$aj$ copies of
\[
        0\longrightarrow\OO_L(-1)
        \xto{(z_0,z_1)^{\tr}}\OO_L^2
        \longrightarrow\OO_L(1)\longrightarrow0
\]
and a trivial summand of rank $(b-2a)j$ on the right.
This proves the splitting on every line. The argument involves
a choice of complement on the individual line and does not
assert a global choice over the variety of lines.

\subsection{Morphisms from evaluation}

The cohomology of line bundles on projective space
\cite[Chapter~III]{Hartshorne} gives
\begin{equation}\label{eq:sections}
  \pi_*E_h(N)=B_h(N),\qquad R^i\pi_* E_h(N)=0\quad (i>0).
\end{equation}
These equalities follow directly from \eqref{eq:steiner}, so
hold over arbitrary test rings. The right map in the presentation
is the evaluation of global sections relative to the base.
Its kernel, twisted by one, is the pullback of $A_h(N)$.
A bundle map therefore gives a map of the two presentations.
On the left it is induced by a unique map of the source
modules because $\pi_*\OO=\OO_S$. Comparing the three
coefficients gives a morphism of triples.

Conversely, any morphism of triples gives a map of the
presentations and hence of their cokernels. The two constructions
are inverse by the description of evaluation. Undoing the
reflections and the identity arrow now gives
\begin{equation}\label{eq:fully}
   \Hom_{\PP^2_S}\big(E_h(N),E_h(N')\big)
             \simeq \Hom_{D,C}(N,N').
\end{equation}
The right side means maps commuting with both operators,
using the operators on the two respective modules. This works
locally on the base as well. In particular
$\pi_*\EEnd(E_h)=\OO_S$ for the pair of
Proposition~\ref{prop:scalar}, universally after base change.

\subsection{Natural cohomology in all characteristics}

\begin{prop}\label{prop:natural}
Each $G=E_h(N)$ has natural cohomology on geometric fibres.
For twists $l\ge0$ only $H^0$ can be nonzero, and $G(-1)$
is acyclic. At $l=-2,-3$ only $H^1$ can be nonzero, and at
$l\le-4$ only $H^2$ can be nonzero.
\end{prop}

\begin{proof}
Work on one geometric fibre and use the presentation with
source $A$ and target $B$. The statement for $l\ge-1$ and
the vanishing of $H^0$ for all negative twists follow at once
from the cohomology of $\OO(l)$ on the plane. We have
$H^2(G(-2))=0$ by the presentation. By Serre duality,
$H^2(G(-3))^\vee=H^0(G^\vee)$. A section of $G^\vee$
is a linear functional on $B$ vanishing on the three images.
Their sum is $B$ since $M_h(N)$ is a reflection. Thus this
space is zero.

For the remaining twists we show that $G^\vee(2)$ is
zero-regular. The dual resolution gives $H^2(G^\vee)=0$.
The other required vanishing, $H^1(G^\vee(1))=0$, is
equivalent to surjectivity of
\begin{equation}\label{eq:symm}
 B^\vee\otimes H^0(\OO(1))\longrightarrow
 A^\vee\otimes H^0(\OO(2)).
\end{equation}
In the dual monomial basis an element of the dual of the
target is an array $v_{ij}\in A$ with $i\le j$. Put
$v_{ji}=v_{ij}$. The kernel of the dual map is given by
\[
                     \sum_i u_i v_{ij}=0
                       \quad\text{for each }j.
\]
Indeed the coefficient of $x_i x_j$ with $i<j$ gets one
contribution from each order, while the coefficient of $x_i^2$
gets just one. This uses the dual of the monomial basis, so
no division by two is involved.

Write $w_i$ for the preceding triple. Its column is the kernel
of the row of $u$. Hence $v_{ij}=w_i h_j$ for some vectors
$h_1,h_2,h_3$. The equality $w_2h_3=w_3h_2$ forces
$h_2=h_3=0$. For the first preceding triple use
\eqref{eq:arrows}, and for all later ones use
Proposition~\ref{prop:pencils}. Then $w_2 h_1=w_1 h_2=0$
gives $h_1=0$. This proves surjectivity in \eqref{eq:symm}.

By persistence of Castelnuovo--Mumford regularity
\cite{Mumford,Nitsure}, $H^1(G^\vee(l))=0$ for $l\ge1$.
Duality gives the required vanishing for $G(l)$ at $l\le-4$.
\end{proof}

\begin{cor}\label{cor:table}
For $h=2$ the cohomology table for $G=E_2(N)$ on a geometric
fibre is determined by
\[
              \chi(G(l))=\frac{j}{2}(l+1)(3l+10)
\]
and the positions in Proposition~\ref{prop:natural}. In
particular $h^1(G(-2))=2j$ and $h^1(G(-3))=j$.
\end{cor}

\begin{proof}
Expand \eqref{eq:P} and apply the proposition.
\end{proof}

For all $h$ the Euler polynomial is
$j(l+1)((b-a)l+2b)/2$. The root distinct from $-1$ is
$-2b/(b-a)$, strictly between $-4$ and $-3$ because
$2<b/a<3$. This gives the same change in cohomological
degree at every step.

\section{Recovering a linear presentation}\label{sec:regularity}

The forward construction uses vector bundles throughout.
The inverse problem begins with a coherent quotient. We first
give a criterion under which its presentation is determined by
two vanishing conditions. We work over an algebraically closed
field on $\PP^2$ in this section and the next.

\subsection{Two tests on an exact sequence}

Write $\deg F$ for the degree of the determinant of a torsion-free
sheaf $F$ against a line, and $\mu(F)=\deg F/\rk F$ for its
slope in positive rank. We use the determinant of the double
dual of the top exterior power. For a sheaf of rank $d$ and
degree $e$ the leading terms of its Hilbert polynomial are
\begin{equation}\label{eq:hilblead}
                      \frac d2 z^2+\left(\frac{3d}2+e\right)z .
\end{equation}
For torsion-free sheaves this follows also by taking the first
difference of the polynomial on restriction to a general line,
which avoids the finite non-locally-free locus. See
\cite[Chapter~1]{HL} for the conventions on degrees and
reduced Hilbert polynomials.

Let $E$ be a Steiner bundle on the plane with a linear
presentation as in \eqref{eq:steiner}. Consider an exact sequence
\begin{equation}\label{eq:short}
                0\longrightarrow F\longrightarrow E
                 \longrightarrow Q\longrightarrow0
\end{equation}
with torsion-free ends. The arguments below also allow one
end to be zero. We recall that on the plane a coherent sheaf
$G$ is zero-regular if
$H^1(G(-1))=H^2(G(-2))=0$. Such a sheaf is generated by its
sections, with $H^i(G(l))=0$ for $i>0$ and $l\ge-i$ by
the regularity theorem \cite{Mumford,Nitsure}.

\begin{lem}\label{lem:regular}
If
\begin{equation}\label{eq:two}
       H^0(Q(-1))=0,\qquad \Hom(F,\OO(-1))=0 ,
\end{equation}
both $F$ and $Q$ are zero-regular, and $F(-1),Q(-1)$ are
acyclic.
\end{lem}

\begin{proof}
The linear presentation shows that $E(-1)$ is acyclic and
$H^2(E(-2))=0$. Thus $H^0(F(-1))=0$ and
$H^1(F(-1))\simeq H^0(Q(-1))=0$. By Serre duality
\[
          H^2(F(-2))^\vee\simeq\Hom(F,\OO(-1))=0.
\]
This proves zero-regularity of $F$, so $H^2(F(-1))=0$
as well. The sequence at twist $-1$ now gives acyclicity of
$Q(-1)$. Its missing regularity condition is
$H^2(Q(-2))=0$, which follows from that of $E$ because the
plane has cohomological dimension two.
\end{proof}

\subsection{An intrinsic evaluation kernel}

\begin{lem}\label{lem:eval}
Suppose a torsion-free sheaf $G$ on the plane is zero-regular
with $G(-1)$ acyclic. Then its evaluation has kernel
$K_G$ and there is a canonical exact sequence
\begin{equation}\label{eq:evaluation}
 0\longrightarrow H^0(K_G(1))\otimes\OO(-1)
 \longrightarrow H^0(G)\otimes\OO
 \longrightarrow G\longrightarrow0 .
\end{equation}
The two vector spaces have dimensions $\deg G$ and
$\rk G+\deg G$, respectively.
\end{lem}

\begin{proof}
Evaluation is surjective. The kernel $K_G$ is a vector bundle.
Indeed at a closed point a nonzero torsion-free module has
depth at least one on the regular surface, so its first
syzygy has depth at least two and is free by the
Auslander--Buchsbaum formula. At codimension one torsion-free
modules are free since the local ring is a discrete valuation
ring. These standard local facts are treated, for example,
in \cite{Eisenbud}.

The map on global sections of the evaluation is the identity,
so $H^1(K_G)=0$. Acyclicity of $G(-1)$ and $\OO(-1)$ gives
$H^2(K_G(-1))=0$. Thus $K_G(1)$ is zero-regular and generated.
Put $p=\rk K_G$, $e=\deg G$. Exactness at twist $-1$
gives $\chi(K_G(-1))=0$, and
$H^2(K_G)=0$ by $H^1(G)=0$. Since $H^0(K_G)=0$ as well,
$\chi(K_G)=0$. The first difference at zero of the Hilbert
polynomial of $K_G$ is $p-e$ by \eqref{eq:hilblead}. It
follows that $p=e$.

The generated bundle $K_G(1)$ therefore has trivial determinant
since $\Pic(\PP^2)=\ZZ[\OO(1)]$. Pick $p$ sections giving a
basis at one point. Their determinant is a nonzero constant,
so they give an isomorphism on the whole plane. Evaluation
of all sections of this trivial bundle is itself an isomorphism,
independently of the choice. This gives \eqref{eq:evaluation}
and both dimensions. For $p=0$ the conclusion is immediate.
\end{proof}

The lemma allows $G$ to fail to be locally free. For example
the ideal of a point twisted by one has a linear presentation,
and the presenting map fails to have full fibre rank at the
point. A later argument is needed to show that the two
presentations in the problem give vector bundles everywhere.

\begin{prop}\label{prop:linear}
Under \eqref{eq:two} the canonical presentations of $F,E,Q$
give a short exact sequence of triples with three arrows.
In particular the presentation of $F$ gives a subrepresentation
of the presentation of $E$ with dimensions
\[
                           (\deg F,\ \rk F+\deg F).
\]
\end{prop}

\begin{proof}
By Lemma~\ref{lem:regular} and the regularity theorem,
$H^1(F)=0$, so the sequence of section spaces is exact.
The diagram of evaluations has exact rows of sections tensored
with $\OO$ and exact rows of evaluated sheaves. The kernel
sequence is consequently exact by the snake lemma. Twist it
by one. By Lemma~\ref{lem:eval} this is a short exact sequence
of trivial bundles. Taking sections is exact here since
$H^1(\OO)=0$. The resulting maps commute with all three arrows
by comparing coefficients of the three coordinates. Finally
the evaluation presentation of $E$ identifies with its original
one as in \eqref{eq:sections}.
\end{proof}

\section{Semistability and the absence of torsion}\label{sec:saturation}

Keep the notation of the preceding section. Suppose the triple
presenting $E$ has dimensions $(an,bn)$, where $b>2a>0$,
and satisfies \eqref{eq:exp} with $\lambda=b/a$. Write
\[
                       \mu=\frac{a}{b-a}<1.
\]
Slope semistability is the condition that every subsheaf of
strictly smaller positive rank have slope at most $\mu$.
Equivalently every torsion-free quotient of strictly smaller
positive rank has slope at least $\mu$. The corresponding
strict conditions define slope stability. Gieseker semistability
uses the eventual comparison of Hilbert polynomials divided by
rank. We use the hyperplane polarization throughout.

\subsection{A quotient of minimum slope}

\begin{prop}\label{prop:semi}
The bundle $E$ is slope semistable. Every saturated subsheaf of
the same slope has a linear presentation giving an equality
subrepresentation. The quotient by such a subsheaf also has a
linear presentation. Both ends have the same reduced Hilbert
polynomial as $E$ when nonzero.
\end{prop}

\begin{proof}
If $E$ is unstable, choose among nonzero torsion-free quotients
one of smallest slope and call it $Q$. Such a slope exists.
Every quotient is generated and a generated torsion-free sheaf
has nonnegative degree by taking a nonzero determinant of
sections. The possible positive ranks are bounded by $\rk E$.
Thus the nonnegative slopes belong to a discrete set.

By assumption $\mu(Q)<\mu$. Since $Q$ has minimum slope, every
nonzero torsion-free quotient of $Q$ has slope at least
$\mu(Q)$, so $Q$ is semistable. A nonzero section of $Q(-1)$
would give an injection $\OO(1)\to Q$. Its degree contradicts
semistability if $\rk Q>1$, and if $\rk Q=1$ the injection
would imply $\deg Q\ge1$. Thus $H^0(Q(-1))=0$.

Let $F$ be its kernel. A nonzero map $F\to\OO(-1)$ would have
a torsion-free image $J$ of rank one and degree at most $-1$.
Writing $F'$ for its kernel gives
\[
                     0\longrightarrow J\longrightarrow
                       E/F'\longrightarrow Q\longrightarrow0 .
\]
The middle term is torsion-free, of slope strictly below
$\mu(Q)$, contradicting minimality. This proves both conditions
in \eqref{eq:two}.

By Proposition~\ref{prop:linear} the subrepresentation given
by $F$ satisfies
\[
              a(\rk F+\deg F)\ge b\deg F,
           \qquad \text{hence}\qquad \mu(F)\le\mu .
\]
This contradicts $\mu(Q)<\mu$ by additivity of ranks and
degrees. Thus $E$ is slope semistable.

Let $F\subset E$ now be a saturated proper subsheaf of positive
rank with slope $\mu$. Its quotient $Q$ is torsion-free by
saturation. Both ends are semistable of slope $\mu$, using
subsheaves for $F$ and quotients for $Q$. Hence
$H^0(Q(-1))=0$ as above, and a nonzero map $F\to\OO(-1)$ is
impossible by semistability. We again have the presentations
of Proposition~\ref{prop:linear}, this time at equality.
For an end $G$ the Hilbert polynomial divided by rank is
\begin{equation}\label{eq:reduced}
             (1+\mu)\binom{z+2}{2}-\mu\binom{z+1}{2},
\end{equation}
by \eqref{eq:evaluation}. This proves the last assertion.
\end{proof}

This gives the slope implication in our range by elementary
regularity. Compare the Beilinson argument in
\cite[Proposition~6.6.2]{BF}. The use of minimum slope above
avoids making any choice of a filtration in families.

\subsection{Saturation at the prescribed polynomial}

For a positive-rank subsheaf $F\subset E$ let $F^{\rm sat}$
be the inverse image of the torsion subsheaf of $E/F$. If
$F^{\rm sat}/F$ has a component in dimension one, it has
strictly positive degree. Indeed its first Chern class is
the effective divisor whose coefficients are the generic
lengths on the curves of its support. Otherwise that quotient
has finite length, including the possibility of length zero.
In particular saturation cannot decrease the degree.

\begin{cor}\label{cor:gieseker}
The bundle $E$ is Gieseker semistable.
\end{cor}

\begin{proof}
A subsheaf of smaller slope has smaller reduced polynomial
for all sufficiently large twists by \eqref{eq:hilblead}.
For a subsheaf of smaller positive rank and equal slope,
saturation preserves the slope by semistability and has
reduced polynomial \eqref{eq:reduced}. Its polynomial bounds
that of the original subsheaf from above. A proper subsheaf
of full rank has smaller polynomial since the difference is
the Hilbert polynomial of a nonzero torsion sheaf.
\end{proof}

\begin{thm}\label{thm:ends}
Let $E=E_h(H)$ be formed as in Section~\ref{sec:cohom}, for
$h\ge2$ and a pair without one-dimensional geometric composition
factors. Every coherent quotient of polynomial $P^{(h)}_{n-r}$
for $0<r<n$ on a geometric fibre is of the form
\begin{equation}\label{eq:ends}
           E_h(H)\longrightarrow E_h(H/N)
\end{equation}
for a unique invariant subspace $N$ of dimension $r$.
Its kernel is $E_h(N)$. Both ends are vector bundles with
the splitting, semistability and natural cohomology described
in Theorem~\ref{main:C}.
\end{thm}

\begin{proof}
Let $F$ be the kernel. Its polynomial is $P^{(h)}_r$,
so it has rank $(b-a)r$ and degree $ar$. Its slope is
$\mu$, so saturation adds no divisor. By
Proposition~\ref{prop:semi} the saturation has polynomial
$P^{(h)}_r$ as well. The only possible remaining difference
is a finite-length sheaf, whose length would be the difference
of constant terms. Hence $F$ is saturated. This excludes
both kinds of torsion in the original quotient.

Apply Proposition~\ref{prop:linear} at equality. The two
presentations give a subrepresentation of dimension vector
$(ar,br)$ and its quotient. By \eqref{eq:allr} the former
comes from a unique $N$, and exactness identifies the latter
with the reflected quotient triple of $H/N$. The maps are
the actual maps of presentations. By
Proposition~\ref{prop:pencils} for both invariant subquotients,
their column maps of linear forms are everywhere injective
on fibres over points of the plane. Thus both cokernels
are vector bundles. Conversely every $N$ gives the short
exact sequence of such bundles, including \eqref{eq:ends}.
The preceding results apply to the triples of $N,H/N$ as
well.
\end{proof}

\subsection{Every equal-slope saturation}

The polynomials in Theorem~\ref{thm:ends} exhaust all possibilities
for proper positive-rank saturated kernels at this slope.
Indeed $\gcd(a,b)=1$ by the recurrence and hence
$\gcd(a,b-a)=1$. Equality of slopes forces
$\rk F=(b-a)r$ for an integer $r$, and
\eqref{eq:reduced} forces the polynomial. Thus over a
geometric point the entire partially ordered set of saturated
subsheaves of slope $\mu$, with zero and the full bundle
adjoined, is identified with the invariant-subspace lattice.
The order assertion follows from functorial evaluation and
\eqref{eq:allr}. The correspondence in families will use
these same operations.

\section{Comparison on the universal families}\label{sec:universal}

We now work over $S$ again. Equality on all geometric fibres
would not by itself give the desired comparison. For instance,
a map from a reduced point to its infinitesimal thickening can
be bijective on all geometric points. We describe inverse maps
on the universal objects.

\subsection{Two facts on flat families}

We state the exact base change facts we use. Let $T$ be
noetherian and $p:\PP^2_T\to T$ the projection. Suppose $G$ is
a coherent sheaf on the relative plane, flat over $T$.
\begin{enumerate}
\item If every geometric fibre is a vector bundle, then $G$
is locally free. Indeed at a point choose lifts of a basis in
the fibre over the residue field, where freeness can be checked
after field extension. This gives a surjection from a free
module by Nakayama. Its kernel is of finite type and is zero
on the fibre by flatness, hence vanishes by Nakayama again.
\item If $H^i(G_t)=0$ for $i>0$ on every geometric fibre and
$h^0(G_t)=m$ there, then $p_*G$ is locally free of rank $m$
and its formation commutes with arbitrary base change.
This is the vanishing case of cohomology and base change
\cite[Chapter~III, Section~12]{Hartshorne}. In the finite
free complex computing cohomology over an affine neighborhood,
one may split off the maps of full rank at the last term
successively, in descending positive degrees. The remaining
complex is concentrated in degree zero. This description
explains why a flatness hypothesis on subsequent base changes
is unnecessary.
\end{enumerate}
In the second statement the computation uses a complex in
nonnegative degrees valid for tensoring by any module, as
provided by the cohomology theorem for projective flat
families. No inference of local freeness from constant
dimensions alone is required.

\subsection{From the Quot family to the triple}

Let $T=\Quot^{P^{(h)}_{n-r}}(E_h)$ for a pair as in
Theorem~\ref{thm:ends}. On $\PP^2_T$ write the universal
sequence as
\[
               0\longrightarrow F\longrightarrow (E_h)_T
                 \longrightarrow Q\longrightarrow0 .
\]
Here $F$ is flat over $T$ as the kernel of a surjection of
flat sheaves. The sequence is exact after every base change.
By Theorem~\ref{thm:ends} and the first fact above,
$F,Q$ are vector bundles on the entire relative plane.

For each term $G$ put
\[
                 B(G)=p_*G,\qquad
                 K(G)=\ker(p^*B(G)\to G),\qquad
                 A(G)=p_*(K(G)(1)).
\]
The bundles $B(G)$ are locally free and compatible with base
change by the second fact. The evaluation maps are surjective
on the fibres by Lemma~\ref{lem:eval} and hence surjective.
Their kernels are vector bundles and their formation commutes
with base change. Thus $K(G)(1)$ is on each geometric fibre
a trivial bundle of the prescribed rank. The second fact
applies once more, and evaluation
\[
                        p^*A(G)\to K(G)(1)
\]
is an isomorphism by the fibrewise test. We have obtained
the relative linear presentations without choosing bases
on the parameter scheme.

The sequence of $B$-bundles is exact on all geometric fibres
by $H^1(F_t)=0$ and base change. It is exact over $T$.
For example the last map is a surjection of bundles, and the
map from the first term to its kernel is an isomorphism on
fibres and hence an isomorphism. The same holds for the
sequence of $A$-bundles by the fibrewise evaluation kernel
sequence. The diagram

\[
\begin{array}{ccccc}
 p^*A(F)(-1)&\longrightarrow&p^*A((E_h)_T)(-1)
                               &\longrightarrow&p^*A(Q)(-1)\\
 \big\downarrow&&\big\downarrow&&\big\downarrow\\
 p^*B(F)&\longrightarrow&p^*B((E_h)_T)&\longrightarrow&p^*B(Q)\\
 \big\downarrow&&\big\downarrow&&\big\downarrow\\
 F&\longrightarrow&(E_h)_T&\longrightarrow&Q
\end{array}
\]
has short exact rows and columns with zeros at the ends
understood. Each entry in a linear map in the top half has
a unique expansion in the relative coordinates $x_1,x_2,x_3$.
Consequently $A(F),B(F)$ form a subrepresentation of
$(M_h)_T$ of dimensions $(ar,br)$. The middle presentation
is canonically the original one by \eqref{eq:sections}.

\subsection{From the triple back to the Quot family}

On $\Gr_{(ar,br)}(M_h)$ take the tautological pair of
subbundles, together with the quotient triple. They are
reflections of a common invariant subbundle and its quotient
by Proposition~\ref{prop:reflection}. Both linear presentations
are subbundle inclusions on the relative plane by
Proposition~\ref{prop:pencils} and Lemma~\ref{lem:pivot}.
Taking cokernels gives an exact sequence of bundles. The
last one is flat over the base with the prescribed Hilbert
polynomial. This is a morphism to $T$.

Starting with a subrepresentation, applying this construction
and taking sections recovers its target subbundle by
\eqref{eq:sections}. The kernel of evaluation recovers its
source subbundle and the arrows. Starting instead with the
universal quotient, taking its two vertex bundles and then
cokernels returns the quotient in the diagram above. Hence
the two morphisms are inverse. We have proved the following
comparison.

\begin{thm}\label{thm:compare}
Under the composition-factor hypothesis there are isomorphisms
over $S$
\begin{equation}\label{eq:comparison}
 \Quot^{P^{(h)}_{n-r}}(E_h)
     \simeq \Gr_{(ar,br)}(M_h)
     \simeq \Inv_r(D,C)
\end{equation}
for every $h\ge2$ and $0<r<n$. They commute with arbitrary
base change and preserve and reflect inclusions of kernels.
\end{thm}

\begin{proof}
It remains to justify the order claim over arbitrary test
schemes. For an inclusion of kernels the induced map of
evaluations gives inclusions on both vertex bundles since
their maps to the original vertices are subbundle inclusions.
The evaluation and pushforward descriptions just proved on
the universal families commute with all pullbacks. Conversely
an inclusion on both vertices induces a map of presentations
whose cokernel map commutes with the injections into $E_h$.
This is exactly the desired inclusion. Now apply
\eqref{eq:allr}.
\end{proof}

In particular, on the product of any two such Quot schemes
the nesting condition is closed. It is given by the vanishing
of maps of vertex bundles, or, using Corollary~\ref{cor:det},
by the source inclusion alone. For a kernel inclusion the
induced quotient map is unique and its kernel is locally
free on the relative plane as the kernel of a surjection
of bundles. Thus these incidences have the ordinary meaning
of flags of flat quotients. The same reasoning over fibre
products handles any finite list of inclusions.

\section{Proof of the realization theorems}\label{sec:proof}

\subsection{The stable factors}

Let $N$ be a simple composition factor of the original pair
on a geometric fibre. By hypothesis $\dim N\ge2$.
Since \eqref{eq:allr} applies to the pair on $N$, the bundle
$E_h(N)$ has no proper saturated positive-rank subsheaf of
the same slope by Section~\ref{sec:saturation}. It is slope
semistable, so it is slope stable. Indeed, any equal-slope
subsheaf of smaller rank would have an equal-slope saturation.
It is also Gieseker stable, by the comparison of Hilbert
polynomials in \eqref{eq:hilblead}.

Take a composition series of $H$ on that fibre. Exactness
of reflection and of the corresponding presentations gives
a filtration by subbundles with the $E_h(N)$ as successive
factors, counted with multiplicities. All the factors have
the same slope and reduced Hilbert polynomial. Thus the
filtration is a Jordan--H\"older filtration for both
semistability conditions. In the situation of
Proposition~\ref{prop:scalar} the graded bundle is
\begin{equation}\label{eq:graded}
             E_h(N_*)\oplus\bigoplus_i E_h(N_i)^{\oplus d_i},
\end{equation}
where $N_*$ is the last diagonal pair of size $t$ and $N_i$
is the individual pair of size $w_i$ at the corresponding
vertex. This expression is independent of all the original
arrow choices. The upper triangular maps can change the
extensions and the quotient schemes while \eqref{eq:graded}
is held fixed.

\subsection{One projective scheme}

\begin{proof}[Proof of Theorem~\ref{main:A}]
Use Lemma~\ref{lem:veronese} to obtain quadrics when needed.
The pair of Proposition~\ref{prop:small} gives
$\Inv_r(D,C)\simeq X$ with the stated size estimate.
By Proposition~\ref{prop:scalar} it has scalar centralizer
and satisfies the composition-factor hypothesis on every
geometric fibre. Form the second reflection and use
\eqref{eq:bexplicit} to obtain \eqref{eq:main}. The map on
the plane is a subbundle inclusion by
Proposition~\ref{prop:pencils}. The splitting along lines,
simplicity and cohomology follow from
Section~\ref{sec:cohom}. Proposition~\ref{prop:semi} and
Corollary~\ref{cor:gieseker} give the two semistability
assertions.

Apply Theorem~\ref{thm:compare} at $h=2$. It gives the full
Quot scheme, and Theorem~\ref{thm:ends} together with the
universal family argument gives all the assertions about
the two ends. The formula \eqref{eq:bexplicit} is affine
linear in $D,C$. The construction in
Section~\ref{sec:small} is affine linear in the coefficients
of the quadrics. Finally \eqref{eq:graded} proves the
graded assertion on the geometric fibres.
\end{proof}

For the arithmetic example in the introduction use
Example~\ref{ex:one} with $s=p^a$ over $\ZZ$. The resulting
bundle has rank $3\cdot16=48$ and the quotient polynomial
is $P_{11}$. Its geometric graded factors come from the
pairs of sizes $3,2,8$ with multiplicities $2,1,1$,
respectively, over each given algebraically closed field.

\subsection{Simultaneous realization}

\begin{proof}[Proof of Theorem~\ref{main:B}]
We may assume $I$ is nonempty, adjoining an unused point
if necessary. Apply Proposition~\ref{prop:relations} to
obtain one bipartite representation $M$ and dimension vectors
$e(u)$. Apply Proposition~\ref{prop:pair} with $t$ strictly
larger than the rank of the original block sum. Then
$r_u=r(e(u))$ is positive by the isolated source at $u$,
strictly less than $n$, and the $r_u$ are all distinct.
The weights are positive, so $u<v$ implies $r_u<r_v$.
By Theorem~\ref{thm:compare} at $h=2$,
\[
  X_u\simeq\Gr_{e(u)}(M)
      \simeq\Inv_{r_u}(D,C)
      \simeq\Quot^{P_{n-r_u}}(E_2).
\]
The bundle has the stated properties by the same arguments
as for Theorem~\ref{main:A}. The last two isomorphisms preserve
and reflect containment of the selected subobjects over
every test scheme. For a cover $u\dlt v$ the first
isomorphisms transport this containment to the equations
of $Z_{uv}$ by Proposition~\ref{prop:relations}. Intersecting
the closed conditions gives the simultaneous assertion.
For a chain, nesting on consecutive pairs implies every
other required inclusion by transitivity, and the induced
maps of quotients are unique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:C}]
Use the same original pair as in either proof and take $h$
reflections. The bundle presentation and the comparison follow
from \eqref{eq:steiner} and \eqref{eq:comparison}. None of the
arguments for the geometric properties depended on the choice
of $h\ge2$. The graded description \eqref{eq:graded} also holds
at every such step.
\end{proof}

\subsection{A version with a nonnoetherian base}

\begin{cor}\label{cor:descent}
Let $R$ be any commutative ring. For projective presentations
and closed correspondences given by finite lists of homogeneous
and bihomogeneous equations the assertions of
Theorems~\ref{main:A}--\ref{main:C} hold over $\Spec R$,
using finitely presented flat quotients on test schemes.
\end{cor}

\begin{proof}
Take the subring $R_0$ generated over the image of $\ZZ$ by
all coefficients in the lists. It is noetherian by the
Hilbert basis theorem. Define the projective schemes over
$R_0$ by the same homogeneous lists, and define each relation
inside the product by the same relative equations. These
schemes pull back to the given ones. The bundle, the Quot
functors represented by the indicated schemes and the incidence
conditions all pull back by the comparison on arbitrary test
schemes. The geometric assertions are checked by evaluating
the same formulas over algebraically closed fields receiving
a map from $R$.
\end{proof}

\section{Maps, flags and prescribed fibre products}\label{sec:maps}

We draw a few consequences of the simultaneous assertion.
Their scheme structures are of particular interest when a
relation changes its fibres over an infinitesimal thickening.

\subsection{Two projective spaces as endpoints}

\begin{cor}\label{cor:spaces}
For every closed subscheme $Z$ of
$\PP^u_S\times_S\PP^v_S$ there is a bundle $E$ of
Theorem~\ref{main:A} with two full Quot schemes isomorphic
to $\PP^u_S$ and $\PP^v_S$, whose flag Quot scheme is $Z$
with both given projections.
\end{cor}

\begin{proof}
Use the two-element chain with these two schemes and the one
closed correspondence $Z$. In Lemma~\ref{lem:veronese}
the Veronese maps change only the chosen presentations of
the two projective spaces. Under their intrinsic isomorphisms
with the endpoint schemes, the nesting condition is precisely
the given closed subscheme.
\end{proof}

Taking a projective scheme embedded in $\PP^u_S$ and its
graph in $\PP^u_S\times_S\PP^u_S$ gives a scheme of flags
with two projective spaces of the same dimension as endpoints.
In this instance two conditions are being imposed by a single
inclusion. It forces equality of the two points and membership
in the prescribed scheme. For $u\ge1$ the endpoints are
positive-dimensional even if the given scheme is finite.

Take for instance $S=\Spec k$ and
$Z\subset\PP^1\times\PP^1$ given by
\[
                     x_0 y_1-x_1 y_0=0,\qquad x_1^e=0
                     \qquad(e\ge2).
\]
The flag scheme has a single geometric point with local ring
$k[t]/(t^e)$, while both Quot schemes are smooth curves.
Indeed both coordinates lie in the charts $x_0y_0\ne0$ and
the first equation identifies their parameters. If a family
of the two quotients over a local Artin ring has parameters
$s,t$, the second is a quotient of the first precisely when
$s=t$ and $s^e=0$. This gives a concrete distinction between
a set-theoretic incidence and the one in Theorem~\ref{main:B}.

\subsection{A complete flag diagram for composable maps}

For $d\ge2$ let $X_1,\ldots,X_d$ be projective schemes and let
$Z_i\subset X_i\times_S X_{i+1}$ be closed correspondences.
Write $p_i$ for the indicated quotient polynomial at the
$i$th position of a chain. For the bundle supplied by the
theorem there is a natural identification
\begin{equation}\label{eq:flagprod}
 \Flag_{p_1,\ldots,p_d}(E)
     \simeq Z_1\times_{X_2}Z_2\times_{X_3}\cdots
                     \times_{X_{d-1}}Z_{d-1}.
\end{equation}
Here $\Flag$ parametrizes all quotient flags with the specified
polynomials and the fibre products use the two ordinary
projections of adjacent correspondences. The identity follows
on functors since a flag is exactly a compatible list of pairs.
It applies to every consecutive interval of the chain, with
the same bundle. All projections to such intervals are the
maps forgetting the other kernels.

For a sequence of morphisms $X_i\to X_{i+1}$ take their
graphs, which are closed by separatedness. The right hand
side of \eqref{eq:flagprod} is then $X_1$. Its maps to the
successive Quot schemes are the successive composites of
the given morphisms. In particular one can prescribe a
projective morphism together with a factorization into any
fixed finite number of projective morphisms.

\begin{rem}
An incidence between two nonconsecutive positions, taken by
itself, need not recover the composite relation. The flag
scheme remembers the intermediate choices, and its projection
to the product of the two endpoints is the corresponding
map from the fibre product. This distinction is already
visible in the possible multiplicities of intermediate lifts.
\end{rem}

\subsection{All binary constraints in a finite diagram}

For a finite set $J$ let $X_j$ be projective and take any
finite list of closed binary conditions on these schemes,
allowing repeated ordered pairs and conditions on a scheme
with itself. The functor of solutions selects one point of
each $X_j$ and tests all the conditions on those points.
It can be represented using the Quot schemes of one bundle
and only inclusions of kernels as follows.

\begin{cor}\label{cor:binary}
There are two ranks for each $j$ in a single bundle, each
with full Quot scheme isomorphic to $X_j$. The solution
scheme is the closed scheme in the product of these Quot
schemes defined by a list of kernel inclusions. Its map to
either copy of $X_j$ is the given coordinate projection.
\end{cor}

\begin{proof}
Take a partially ordered set of height two with a lower copy
$j^-$ and an upper copy $j^+$ for each $j$. Put $i^-<j^+$
for all pairs. All comparisons are covers. For distinct $i,j$
use the intersection of all conditions with that ordered
pair, taking the full product for an empty list. For $i=j$
also intersect with the diagonal. The diagonal forces equality
of the two selections on every test scheme. Apply
Theorem~\ref{main:B} to the resulting list and project
away the redundant copies. Repeating each selected point
gives the inverse.
\end{proof}

For example, one can impose that two maps have the same value
by using their graphs and a common upper vertex. This realizes
the actual fibre product over the target, including its
nilpotents. It also shows how to encode a fixed-point scheme
of an endomorphism by one graph together with the diagonal.
These assertions concern ordinary scheme-theoretic intersections
and fibre products.

\section{Polarizations carried by the realization}\label{sec:pol}

We compute two natural determinant lines. The calculation also
specifies how the Pl\"ucker coordinates record the original
projective polarization. For an invariant scheme
$T=\Inv_r(D,C)$ let $N\subset H_T$ be its universal invariant
bundle and write
\[
                            \mathcal D=\det(N)^\vee .
\]
This is the restriction of the Pl\"ucker line on $\Gr(r,H)$.
Use a fixed basis of $H$ from the construction, so that
$\det H$ is trivial with its chosen trivialization.

\subsection{The two vertex bundles}

\begin{prop}\label{prop:determinants}
Under \eqref{eq:comparison} the Pl\"ucker lines on the two
Grassmannians of the reflected presentation restrict to
$\mathcal D^{\,a}$ and $\mathcal D^{\,b}$, where
$a=s_h$, $b=s_{h+1}$. On the Quot scheme, with universal
quotient $Q$ and projection $p:\PP^2_T\to T$, one has
\begin{equation}\label{eq:detline}
              \det p_* Q(l)\ \simeq\
                  \mathcal D^{\,P^{(h)}_1(l)}
                      \qquad(l\ge0).
\end{equation}
For the smaller construction of Theorem~\ref{main:A} starting
with quadrics on $X\subset\PP^{d-1}_S$, the line $\mathcal D$
is $\OO_X(m+4)$.
\end{prop}

\begin{proof}
For an invariant bundle $J$ the first two determinants
$\det A_0(J)$ and $\det B_0(J)$ equal $\det J$. The determinant
of the exact sequence in \eqref{eq:recur} gives
\[
 \det A_{h+1}(J)=\det B_h(J),\qquad
 \det B_{h+1}(J)\simeq
       (\det B_h(J))^3\otimes(\det A_h(J))^{-1}.
\]
Induction gives powers $s_h,s_{h+1}$. With $J=N$ one obtains
the two Pl\"ucker lines. With $J=H_T/N$ the initial determinant
is $\mathcal D$, so the quotient vertices have determinants
$\mathcal D^a,\mathcal D^b$.

Take sections in \eqref{eq:steiner} for $J=H_T/N$, after
twisting by $l\ge0$. Since $H^1(\OO(l-1))=0$ on the plane,
we have a short exact sequence
\[
 \begin{split}
 0\longrightarrow A_h(J)\otimes H^0(\OO(l-1))
  \longrightarrow B_h(J)\otimes H^0(\OO(l))
  \longrightarrow p_* Q(l)\longrightarrow0 .
 \end{split}
\]
Here the spaces of sections of the line bundles use the fixed
monomial bases over the base ring. At $l=0$ the first space
is zero. Taking determinants gives the exponent
$b\binom{l+2}{2}-a\binom{l+1}{2}$, proving
\eqref{eq:detline}. Finally \eqref{eq:taut} gives
$\det N\simeq\LL^{m+4}$ in the smaller construction.
\end{proof}

\subsection{A Grassmannian embedding already at twist zero}

The quotient spaces of global sections define a morphism
\begin{equation}\label{eq:zeroembed}
          T\longrightarrow \Gr(br,B_h),
          \qquad F\longmapsto H^0(F),
\end{equation}
where we have written the pointwise formula to identify the
map. The relative version uses $p_*F$ on the universal family.

\begin{prop}\label{prop:zero}
The morphism \eqref{eq:zeroembed} is a closed immersion. Its
image is cut out by the $(a(n-r)+1)$-minors of
\[
               A_h\longrightarrow (B_h/V)^{\oplus3},
\]
where $V$ is the tautological subbundle on $\Gr(br,B_h)$
and the map uses the column of the three arrows.
\end{prop}

\begin{proof}
The kernel on any geometric fibre is the largest source
compatible with the selected target. The inequality of ratio
$b/a$ bounds the dimension of this kernel by $ar$. Thus
the map has rank at least $a(n-r)$ everywhere. On the
indicated determinantal scheme Lemma~\ref{lem:pivot} gives a
kernel subbundle of rank $ar$, supplying the subrepresentation.
Conversely any equality subrepresentation factors the column
modulo its target through the quotient of its source, so the
minors vanish. Its source equals the resulting kernel
subbundle by the same lemma.
\end{proof}

In general, Grothendieck's construction of the Quot scheme
uses sections at a sufficiently large twist. Here even the
untwisted quotient on global sections determines the entire
quotient scheme as a closed subscheme of a single Grassmannian.
The map in Corollary~\ref{cor:det} gives a second such embedding
using the space of relations on sections. The respective
Pl\"ucker powers $b$ and $a$ are relatively prime. Consequently
$\mathcal D$ itself can be expressed as a tensor product of
integer powers of the two restricted lines.

\subsection{The determinant line at an endpoint}

For completeness, consider the ranks $r_k$ from
Theorem~\ref{main:B} using the full construction of
Section~\ref{sec:relations}. Give a weight $w(A_i)$,
$w(B_i)$ and so forth to each quiver vertex as in
\eqref{eq:weights}. Let $\LL_k$ be the tautological line of
the chosen projective embedding of $X_k$. Then
\begin{equation}\label{eq:endpoint}
 \begin{split}
   \mathcal D_k&\simeq(\LL_k^\vee)^{\,c_k},\\
   c_k&=w(A_k)+w(B_k)
       +\sum_{i\dlt k}m_{ik}w(A_i)
       +\sum_{k\dlt j}m_{kj}w(B_j).
 \end{split}
\end{equation}
To see this, note that the selected subbundles in $A_k,B_k$
both have determinant $\LL_k$ up to fixed trivial factors.
The kernel in $A_i$ for $i\dlt k$ has determinant
$\LL_k^{m_{ik}}$ by its quotient $(\LL_k^\vee)^{\oplus m_{ik}}$.
The image in $B_j$ for $k\dlt j$ is isomorphic to
$\LL_k^{\oplus m_{kj}}$. All other entries in the rank table
are fixed. Taking the determinant of the weighted direct sum
gives \eqref{eq:endpoint}. For initial Veronese embeddings
of degrees $e_k$ the corresponding power of the original
hyperplane bundle is $e_k c_k$.

\section{Tangent spaces and extensions}\label{sec:tangent}

The description by linear presentations gives a short calculation
of the tangent and first extension spaces. We first work over
a field $k$ and write $N\subset H$ for a common invariant
subspace of dimension $r$, with $J=H/N$ of dimension $j=n-r$.
Let $F=E_h(N)$ and $Q=E_h(J)$ be the kernel and quotient.

\subsection{The two-operator complex}

Put $V=\Hom_k(N,J)$. Write $D_N,C_N$ for the restrictions to
$N$ and $D_J,C_J$ for the induced operators on $J$. Define
\begin{equation}\label{eq:paircomplex}
  \delta:V\to V^{\oplus2},\qquad
  f\longmapsto(D_J f-fD_N,\ C_J f-fC_N).
\end{equation}

\begin{prop}\label{prop:ext}
At the given point the tangent space of the Quot scheme over
$k$ is $\ker\delta=\Hom(F,Q)$. One also has natural isomorphisms
\[
                \Ext^1(F,Q)\simeq\coker\delta,\qquad
                \Ext^i(F,Q)=0\quad(i\ge2).
\]
In particular
\begin{equation}\label{eq:extdim}
          \dim\Ext^1(F,Q)=r(n-r)+\dim T_N\Inv_r(D,C).
\end{equation}
\end{prop}

\begin{proof}
Choose a vector space splitting of $H\to J$. An infinitesimal
deformation of $N$ over $k[\epsilon]/(\epsilon^2)$ is uniquely
the graph of $\epsilon f$ for $f\in V$. Invariance under $D$
is the equation $D_J f=fD_N$, since the remaining graph term
is quadratic in $\epsilon$. The same holds for $C$. The
comparison theorem identifies this tangent space with the
Quot tangent space, and \eqref{eq:fully} identifies it with
$\Hom(F,Q)$. This is the graph calculation underlying the
usual tangent formula \cite{CR,CFK}.

For the assertion about extensions first take any two triples
$M'=(A',B',u')$ and $M''=(A'',B'',u'')$ giving our two
presentations. The following map computes morphisms as its
kernel and extensions of triples as its cokernel.
\begin{equation}\label{eq:threecomplex}
 \begin{aligned}
  \Hom(A',A'')\oplus\Hom(B',B'')&\longrightarrow
                   \Hom(A',B'')^{\oplus3},\\
  (f,g)&\longmapsto (u_i'' f-g u_i')_i .
 \end{aligned}
\end{equation}
Indeed an extension with the double-primed triple as subobject
splits at the two vector spaces. The three upper-right blocks
are arbitrary maps from $A'$ to $B''$. Changing the two
splittings adds exactly the displayed image.

For $M'=M_h(N)$ and $M''=M_h(J)$ the same assertions hold
for global $\Hom$ and $\Ext^1$ on the plane. To see this, apply $\Hom(-,Q)$ to the resolution of $F$.
The higher cohomology of $Q$ and $Q(1)$ vanishes, and the
spaces of sections in the resulting two-term complex are
\[
 \Hom(B',B'')\longrightarrow
 \Hom\big(A',(B'')^{\oplus3}/c_{u''}(A'')\big).
\]
The description of the target follows by taking sections in
the resolution of $Q(1)$. This map is the $g$ part of
\eqref{eq:threecomplex} modulo the image of its $f$ part,
up to the harmless sign of the chosen differential.
The $f$ part is injective since the column is. Thus the
kernel and cokernel agree with those of \eqref{eq:threecomplex}
and there are no higher extensions. The extension identification
can also be read on representatives. A change in the three
off-diagonal blocks adds a linear map
$A'\otimes\OO(-1)\to B''\otimes\OO$, which maps into $Q$
and represents the extension via the resolution of $F$.

Under reflection the extension groups of triples remain
unchanged. Indeed the category of triples with injective
column and the category with surjective row are each closed
under extensions. This follows from the diagram of columns
or rows for an extension and exactness at each vertex.
Their equivalence of Lemma~\ref{lem:equiv} is exact in both
directions by the snake lemma. Hence extensions in either
full subcategory give exactly the extensions in the ambient
category between its objects. One can undo reflections
successively in \eqref{eq:threecomplex}.

At stage zero the identity arrow gives the first component
$f-g$. Eliminate that component by setting $g=f$ in the
remaining two, obtaining exactly \eqref{eq:paircomplex}.
The dimension formula follows from the two dimensions of
that complex.
\end{proof}

This calculation distinguishes an intrinsic tangent space from
a possible space in which obstructions take values. The latter
can be large even at smooth points. For a fixed input scheme
and invariant dimension $r$ we may increase the size of the
last block by arbitrary even amounts. This preserves the
scheme and its tangent spaces by Proposition~\ref{prop:pair}.
It increases the first term on the right in \eqref{eq:extdim}
without bound.

\subsection{The contribution from the original arrows}

There is a more precise comparison over the whole scheme.
Return to the representation $M$ of
Section~\ref{sec:compression}, with subrepresentation scheme
$T=\Gr_e(M)$ and $r=r(e)<t$. Write $N_i\subset M_i$ for its
tautological subbundles, $J_i=M_i/N_i$, and set
\[
 \mathcal V_M=\bigoplus_i\HHom(N_i,J_i),\qquad
 \mathcal W_M=\bigoplus_{\alpha:i\to l}\HHom(N_i,J_l).
\]
All modules in these formulas are pulled to $T$. For each
arrow the differential $\delta_M$ from $\mathcal V_M$ to
$\mathcal W_M$ has component
\[
             (g_i)_i\longmapsto f_{\alpha,J}g_i-g_l f_{\alpha,N}
\]
with the induced and restricted arrow maps. This is the
linearization of the original subrepresentation problem.
Let $\mathcal V=\HHom(N,H/N)$ be the corresponding bundle
on $\Inv_r(D,C)=T$.

\begin{prop}\label{prop:excess}
There is a commutative square of vector bundles with horizontal
subbundle inclusions
\[
 \begin{array}{ccc}
       \mathcal V_M&\longrightarrow&\mathcal V\\
        \big\downarrow\delta_M&&\big\downarrow\delta\\
       \mathcal W_M&\longrightarrow&\mathcal V^{\oplus2}.
 \end{array}
\]
The induced map on horizontal quotients is a subbundle
inclusion. If $\mathcal B$ is its cokernel, then
\begin{equation}\label{eq:excess}
 \begin{gathered}
  0\longrightarrow\coker\delta_M\longrightarrow
     \coker\delta\longrightarrow\mathcal B\longrightarrow0,\\
  \rk\mathcal B=r(n-r)+\rk\mathcal V_M-\rk\mathcal W_M.
 \end{gathered}
\end{equation}
The cokernel sequence remains exact under arbitrary base
change.
\end{prop}

\begin{proof}
In the top row use the direct sums of $1_{w_i}\otimes g_i$
with zero component to the last block. In the bottom row
embed each arrow component at its position in $\Phi$ in
the $C$ component and put zero in the $D$ component.
Both embeddings split as vector bundle maps by projection
to chosen entries. Substitution in \eqref{eq:operators}
gives commutativity.

To test injectivity on horizontal quotients, work at a
geometric point. Let $g:N\to H/N$ have $\delta(g)$ in
the image of the bottom row. Its $D$ component is zero,
so $g$ intertwines all spectral projections obtained from
$D$ in Lemma~\ref{lem:units}. It maps each side to that
same side, and has no component into the frame, as $N$
has no frame part. On each side the diagonal part of
$C_Jg-gC_N$ vanishes since all allowed entries of the
bottom row go from sources to sinks. This forces $g$ to
intertwine the compressed $C$ operators on the two respective
sides. The matrix units obtained there in
Lemma~\ref{lem:units} imply that $g$ is a sum of precisely
the form in the top row. Thus the induced map is injective
on fibres and Lemma~\ref{lem:pivot} applies.

The snake lemma now gives \eqref{eq:excess}, with the rank
computed by subtracting the ranks of the horizontal quotients.
After any base change the horizontal maps and the induced
map are still subbundle inclusions, proving the last assertion.
\end{proof}

For a point of $T$ the sequence in \eqref{eq:excess} compares
the extension space of the original quiver representation with
the space in Proposition~\ref{prop:ext}. It gives an explicit
description of the additional dimensions. It makes no claim
that each extension class is an obstruction attained by some
lifting problem.

\section{A coefficient family with fixed stable factors}\label{sec:coeff}

The smaller construction carries more information than the
zero scheme of the equations. It can distinguish ordered
coefficient lists even when their projective equations
generate the same ideal.

\subsection{The full space of coefficients}

Fix $d\ge1$, $c\ge1$ and take
\[
            B_0=\ZZ[u_{\alpha,ij}:1\le\alpha\le c,\
                                  1\le i\le j\le d].
\]
Write $\theta$ for the ordered list of parameters and put
$q_\alpha(x)=\sum_{i\le j}u_{\alpha,ij}x_i x_j$.
Use the pair of Section~\ref{sec:small} over $B_0$, with the
positions of all arrows and the coordinate surjection $Z$
fixed once and for all. Denote the bundle after $h$
reflections by $E_h(\theta)$. Its relative Quot scheme of
polynomial $P_{n-r}^{(h)}$ is the universal incidence
\begin{equation}\label{eq:coeff}
     \big\{(\theta,[x])\in\Spec B_0\times_{\ZZ}\PP^{d-1}_{\ZZ}
                                      :q_\alpha(x)=0\ \forall\alpha\big\}.
\end{equation}
Over $\PP^{d-1}_{\ZZ}$ this is the total space of a vector
bundle, since the evaluation maps on the $c$ independent lists
of coefficients are surjections to $\OO(2)$. Over the
coefficient space the incidence can have highly nonconstant
fibres.

\begin{thm}\label{thm:hom}
For coefficient lists $\theta,\theta'$ over any commutative
ring $A$, let $I(\theta,\theta')\subset A$ be generated by
the coordinate differences. Then
\begin{equation}\label{eq:hom}
  \Hom_{\PP^2_A}\big(E_h(\theta),E_h(\theta')\big)
                         \simeq \Ann_A I(\theta,\theta') .
\end{equation}
An isomorphism exists exactly when $\theta=\theta'$. Thus
over a field distinct coefficient lists give bundles with
no nonzero maps in either direction.
\end{thm}

\begin{proof}
By \eqref{eq:fully} a map amounts to an intertwiner $T$ of
the two pairs. The first operator $D$ is common. Its three
polynomial projections force $T$ to be block diagonal between
the two sides and the frame. On the frame both pairs restrict
after compression to the same two matrices generating all
matrix units. The frame component of $T$ is therefore scalar
$\lambda$. The off-diagonal equations from the frame imply
$T|_{H_0'}Z=\lambda Z$, so $T$ is scalar on the entire
module. The remaining equations are precisely
$\lambda(\Phi(\theta)-\Phi(\theta'))=0$. Every coefficient
occurs in the last coordinate of its own arrow on a specific
basis entry of the symmetric matrix. Hence these equations
generate exactly the annihilator condition in \eqref{eq:hom}.

An invertible intertwiner must have $\lambda$ a unit, forcing
all differences to vanish. Conversely equal lists give the
identity. The argument takes place in the full matrix ring
over $A$ and includes nilpotent differences.
\end{proof}

\begin{cor}\label{cor:tangentfamily}
Over an algebraically closed field $k$, for fixed $d,c$ the
bundles $E_h(\theta)$ form a family over affine space of
dimension $cd(d+1)/2$ with fixed graded object
\eqref{eq:graded}. Its Kodaira--Spencer map at every point
into $\Ext^1(E_h(\theta),E_h(\theta))$ is injective.
\end{cor}

\begin{proof}
A first-order variation has list $\theta+\epsilon v$ over
$k[\epsilon]/(\epsilon^2)$. If it induces the zero extension
class then the sequence of underlying sheaves
\[
   0\longrightarrow E_h(\theta)\xto{\epsilon}
       E_h(\theta+\epsilon v)\longrightarrow E_h(\theta)
       \longrightarrow0
\]
splits over $k$. A splitting gives a trivialization over the
dual numbers by sending a constant section to its lifted
section and its $\epsilon$ multiple to the corresponding
multiple of that lift. This is an isomorphism by exactness
and agrees with the identity on reduction. Now
Theorem~\ref{thm:hom} forces $\epsilon v=0$, hence $v=0$.
The graded assertion is \eqref{eq:graded}.
\end{proof}

In the displayed sequence the first map is multiplication by
$\epsilon$ on a local lift, independent of that lift. The
geometric points of the family are thus all Gieseker
$S$-equivalent, while every nonzero first-order variation of
the list deforms the bundle nontrivially. On
the whole coefficient family the filtration by the fixed
diagonal layers gives successive quotients pulled back from
the ground field. Thus the distinction between isomorphism
and $S$-equivalence is built into the family itself.

\subsection{Thickened bases in fixed rank}

For $d=c=1$ let $s$ be the only coefficient and retain $h=2$.
On every geometric fibre the bundle has Chern polynomial
$(1-H)^{-32}$ in the plane Chow ring, where $H$ is the
hyperplane class. This follows from \eqref{eq:main} with
$n=16$. In particular all line splittings and all
cohomology dimensions agree by Section~\ref{sec:cohom}.
By Example~\ref{ex:one} the relative Quot scheme is the zero
scheme of the single coefficient, with no restriction on its
multiplicity.

Over $\Spec\ZZ$ set $s=p^a$. For a positive integer $m$,
a quotient over $\ZZ/p^m$ of the specified polynomial exists
if and only if $m\le a$, and in that case it is unique as a
Quot point. This follows by factoring the structure morphism
through $\Spec(\ZZ/p^a)$. Hence the maximal lifting order is
unbounded for this fixed rank, presentation size and polynomial.
Over $k[t]$ the same construction with $s=t^a$ gives the
analogous statement for lifting along $t=0$. These examples
are assertions about the full relative scheme. They do not
require an identification of individual obstruction classes
in \eqref{eq:extdim}.

\section{An arithmetic application of the full functor}\label{sec:arith}

An isomorphism of projective schemes over a number field
controls existence of quotients over every extension. This
allows one to separate simultaneous conditions at finitely
many places from existence in extensions of restricted degree.
We give a construction with a finite \'etale Quot scheme and
a single closed point accounting for all the chosen places.

\begin{thm}\label{thm:local}
Fix a positive integer $h_0$ and an odd prime $\ell$. There is
a bundle as in Theorem~\ref{main:A} on the rational plane whose
indicated Quot scheme $T$ has the following properties.
\begin{enumerate}
\item $T$ is finite \'etale over $\mathbf Q$ of degree
\[
                 \ell\,(1+\ell+\cdots+\ell^{h_0}).
\]
All of its closed points have degree $\ell$.
\item For any list of $h_0$ places of $\mathbf Q$, there is
one closed point of $T$ whose residue field embeds over
$\mathbf Q$ into every completion in the list.
\item There is no point over any finite extension of degree
prime to $\ell$. For some $h_0+1$ places, no one closed point
has the property in part two.
\end{enumerate}
\end{thm}

\begin{proof}
We use the Chebotarev density theorem and elementary cyclotomic
field theory in the form of \cite{Neukirch}. Choose distinct
primes $p_1,\ldots,p_{h_0+1}$ recursively. Choose $p_i$ to
split completely in the compositum of $\mathbf Q(\zeta_\ell)$
and all
\[
        \mathbf Q(\zeta_{p_j}),\qquad
        \mathbf Q(\zeta_\ell,\sqrt[\ell]{p_j})\qquad(j<i).
\]
Here $\zeta_m$ denotes a primitive $m$th root of unity.
All fields whose splitting is required at a given step lie
in a finite Galois extension. Chebotarev permits exclusion
of the previously chosen primes and $\ell$. We get
$p_i\equiv1\bmod\ell$. Let $L_i$ be the unique subfield of
degree $\ell$ in $\mathbf Q(\zeta_{p_i})$. The compositum $L$
of all $L_i$ has Galois group
\[
                         G\simeq\mathbf F_\ell^{\,h_0+1}.
\]
Indeed the Galois group of the cyclotomic field of conductor
$\prod p_i$ is the product of the multiplicative groups modulo
the individual $p_i$, by the Chinese remainder theorem, and
the quotient to the indicated cyclic factors is surjective.

At $p_i$ all $L_j$ with $j<i$ split completely by choice.
If $j>i$, then $p_i$ is an $\ell$th power modulo $p_j$ by
the imposed splitting in the root field at step $j$.
Consequently Frobenius at $p_i$ acts trivially on $L_j$,
since the $\ell$th powers form the unique subgroup of index
$\ell$ in the cyclic group modulo $p_j$. Thus the decomposition
subgroup of $p_i$ in $G$ is exactly the $i$th coordinate
line, using total ramification in $L_i$. Away from the $p_i$
every finite prime is unramified and its decomposition
subgroup is cyclic. Complex conjugation is trivial since
$|G|$ is odd. In particular every place has a decomposition
subgroup of dimension at most one.

Take the projective scheme
\[
               X=\coprod_{W\text{ a hyperplane of }G}
                              \Spec(L^W).
\]
For instance, to see projectivity, choose primitive elements
in these finitely many separable fields and translate them by
rational integers so their minimal polynomials are pairwise
coprime. The affine zero scheme of the product is the required
disjoint union by the Chinese remainder theorem. The
homogenization has no point at infinity since the product
is monic.

For a place $v$, $L^W$ embeds into $\mathbf Q_v$ exactly
when the decomposition group at $v$ is contained in $W$.
Indeed the field is Galois and the local degree is the order
of the image of that group in $G/W$. Any $h_0$ of the
decomposition groups span a proper subspace, hence lie in a
single hyperplane. The $h_0+1$ coordinate lines do not.
Finally a point over a finite extension would give a
subextension of degree $\ell$. There are
$(\ell^{h_0+1}-1)/(\ell-1)$ hyperplanes, by counting nonzero
linear functionals up to scalar. Apply Theorem~\ref{main:A}
to $X$.
\end{proof}

For $\ell=3$ the assertion excludes points over every finite
tower of quadratic extensions, though the same cubic field
can give quotients at any preassigned $h_0$ completions. Points
over an infinite union of such towers would already be defined
at a finite stage, since the residue fields in the construction
are finite. Theorem~\ref{main:C} provides the same examples
at every slope in the sequence. The argument is an application
of the elementary subspace covering construction in $G$.
Its purpose here is to keep the residue fields and the
intersection condition visible in the geometry of the
quotients.

\section{Alternating forms with identical pencils}\label{sec:alternating}

The scheme of equality subrepresentations also has a realization
by three alternating forms. The reversal of inclusions under
annihilators in this realization is useful for flags. We give
the argument over $S$ without any restriction on the residue
characteristics.

As before, fix $h\ge2$, with $a=s_h$ and $b=s_{h+1}$. Let
$u_i:A\to B$ be the three arrows in the presentation of $E_h$,
where $A,B$ have ranks $an,bn$. Form
\[
            V=A\oplus B^\vee,\qquad
            \omega_i=
            \begin{pmatrix}0&-u_i^\vee\\ u_i&0\end{pmatrix}
                       :V\longrightarrow V^\vee .
\]
Our convention for the associated bilinear form is
$(v,w)\mapsto\omega_i(v)(w)$. Thus its value on the diagonal
is zero over every base ring.

\begin{thm}\label{thm:alternating}
For either construction of the original pair the forms have
the following properties on every geometric fibre.
\begin{enumerate}
\item Each nonzero combination has rank $2an$ and the common
radical is zero. Every ordered pair of independent combinations
has the same simultaneous congruence type. Its pencil is the
sum of $an$ copies of
\begin{equation}\label{eq:3pencil}
            \begin{pmatrix}0&-x&-y\\x&0&0\\y&0&0\end{pmatrix}
\end{equation}
and a zero block of order $(b-2a)n$.
\item The forms admit no simultaneous orthogonal direct sum
decomposition into two nonzero summands.
\item For every subspace $L\subset V$,
\begin{equation}\label{eq:altbound}
                   \dim\sum_i\omega_i(L)\ge (a/b)\dim L .
\end{equation}
\end{enumerate}
For every $0<j<n$ the determinantal subscheme of
$\Gr(bj,V)$ defined by the $(aj+1)$-minors of the row on
three copies of the tautological bundle is isomorphic over
$S$ to $\Quot^{P^{(h)}_j}(E_h)$. These isomorphisms take
inclusions of the selected planes to reverse inclusions of
the quotient kernels.
\end{thm}

\subsection{Pencils and orthogonal decompositions}

A nonzero combination of the $u_i$ is injective, hence the
alternating form has the asserted rank. For two independent
combinations their joint map is injective by
Proposition~\ref{prop:pencils}. Choose bases of $B$ using
the two images of a common basis of $A$ and then a complement.
The dual bases give the displayed pencil. A common radical
vector would have its first component annihilated by all the
$u_i$ and its second component zero on all their images.
Both components vanish since any one $u_i$ is injective and
the row is onto.

For the orthogonal assertion regard the triple as a quiver
representation, allowing different bases on source and target.
After reordering the target it is the direct sum of $u$ and
$-u^\vee$. Both have endomorphism ring the scalar field by
Proposition~\ref{prop:scalar}, reflection and duality.
Thus each is indecomposable. Their dimension vectors are
$(an,bn)$ and $(bn,an)$, respectively. A simultaneous
orthogonal decomposition of the forms would give a
decomposition of the representation into two nonzero
summands each having equal vertex dimensions. By the
Krull--Schmidt theorem for finite-dimensional representations
\cite{ARS}, every indecomposable summand must be one of the
two just listed, counted with its given multiplicity. Neither
has equal dimensions, so the required decomposition cannot
exist.

\subsection{Equality and infinitesimal directions}

We spell out a fact about two triples of different ratios.
Suppose $M_1,M_2$ satisfy \eqref{eq:exp} at their total
ratios $\lambda_1<\lambda_2$, respectively. Their direct
sum satisfies it at $\lambda_1$, since a subrepresentation
can be intersected with $M_1$ and projected to $M_2$.
Equality forces the projection to have zero source and zero
target. Indeed if its dimensions are $p,q$, it contributes
$q-\lambda_1 p\ge(\lambda_2-\lambda_1)p$, and if $p=0$
it contributes $q$.

\begin{lem}\label{lem:graph}
Assume the two bounds above hold on every geometric fibre.
Then formation of the direct sum with $M_2$ identifies the
scheme of subrepresentations of $M_1$ of any given dimensions
at equality with the entire scheme at those dimensions in
$M_1\oplus M_2$.
\end{lem}

\begin{proof}
The inclusion in question uses zero in the second summand.
Given a family in the direct sum, its projections to $M_1$
are subbundle inclusions on both vertices by the preceding
fibrewise observation. The family is thus a graph over an
equality subrepresentation $N$ of $M_1$. Its remaining data
are a morphism of triples $N\to M_2$.

On a geometric fibre, the kernel of any such morphism satisfies
the lower bound at $\lambda_1$. Subtracting from equality
for $N$ shows that its image has dimensions $p,q$ with
$q\le\lambda_1p$. The image in $M_2$ also has
$q\ge\lambda_2p$, forcing zero. On the parameter scheme the
morphism equation is the kernel condition for a single map
of bundles of the form \eqref{eq:threecomplex}. The vanishing
of this kernel on fibres implies a subbundle injection by
Lemma~\ref{lem:pivot}. Thus the graph morphism itself vanishes,
also over nonreduced rings. Projection and inclusion now give
the inverse operations.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:alternating}]
The inequality for $u$ has ratio $b/a$. For a
subrepresentation of $-u^\vee$ of dimensions $(p,q)$ the
annihilators give a subrepresentation of $u$ of dimensions
$(an-q,bn-p)$. Therefore
\[
                     a(bn-p)\ge b(an-q),\qquad bq\ge ap .
\]
This gives ratio $a/b$ on the dual. Apply the direct sum
bound to obtain \eqref{eq:altbound} by taking the smallest
target. On the determinantal scheme in the theorem the image
is a subbundle of rank $aj$ by Lemma~\ref{lem:pivot} and
this lower bound. Hence adjoining the target gives the
whole subrepresentation scheme at equality. By
Lemma~\ref{lem:graph} it equals the equality scheme in the
dual summand.

Taking annihilators of subbundles is exact and involutive
on these inclusions and reverses the order. We get the
subrepresentation scheme of $u$ at dimensions
$(a(n-j),b(n-j))$. Theorem~\ref{thm:compare} identifies
it with $\Quot^{P^{(h)}_j}(E_h)$. The construction of the
minimal target by taking images respects containment, so the
only reversal comes from the annihilator operation.
\end{proof}

\begin{cor}\label{cor:net}
Every projective $S$-scheme occurs as the entire equality
scheme in \eqref{eq:altbound} for three alternating matrices
of order $7n$ at a prescribed subspace dimension $5j$.
All nonzero combinations have rank $4n$ on geometric fibres.
For fixed quadratic format the sizes and the pencil type are
independent of the coefficients.
\end{cor}

\begin{proof}
Use Theorem~\ref{main:A} with $h=2$, so $a=2$, $b=5$ and
$j=n-r$. The spaces are free and \eqref{eq:bexplicit} gives
the matrices directly.
\end{proof}

The reversal in Theorem~\ref{thm:alternating} gives a further
consequence. Given any prescribed closed relation between
two projective schemes one can use two dimensions of planes
for the same three alternating forms, with inclusion in the
opposite order of the kernels. The two determinantal schemes
are the specified schemes and the incidence of the planes
is the relation, including its scheme structure.

\section{Scope and questions}\label{sec:questions}

The universality above takes place at a fixed slope for the
kernel and quotient. It depends on the possibility of
nontrivial extensions between stable objects of that slope.
For comparison one can describe the other extreme entirely.

\begin{prop}\label{prop:polystable}
Let $E_h$ be obtained over an algebraically closed field from
a completely reducible pair with no one-dimensional simple
factors. Write the module as
\[
                H=\bigoplus_{i=1}^l N_i\otimes k^{m_i}
\]
with pairwise nonisomorphic simple $N_i$ of dimensions $d_i$.
Then $\Quot^{P^{(h)}_{n-r}}(E_h)$ is isomorphic to
\[
       \coprod_{\substack{0\le e_i\le m_i\\
                          \sum_i d_i e_i=r}}
                          \prod_{i=1}^l \Gr(e_i,k^{m_i}).
\]
\end{prop}

\begin{proof}
The image algebra of the two operators is a finite-dimensional
algebra acting faithfully on the semisimple module $H$. Its
radical kills $H$ and is therefore zero. By the structure
theorem for semisimple algebras over algebraically closed
fields \cite{ARS}, this algebra is the product of the full
matrix algebras on the $N_i$. Every simple block occurs by
faithfulness. After any scalar extension the same matrix
units still act. The subbundles invariant under the two
operators have the form $\bigoplus_i N_i\otimes L_i$ for
subbundles $L_i$ of the multiplicity bundles, by the
matrix-unit argument of Proposition~\ref{prop:pair}. Their
ranks are locally constant with the indicated weighted sum.
Theorem~\ref{thm:compare} proves the formula.
\end{proof}

In particular the polystable bundle of \eqref{eq:graded}
has smooth Quot schemes at these polynomials, even when the
original bundle has singular or nonreduced ones. This gives
a direct comparison inside the same $S$-equivalence class.

Three questions concern the size and range of the construction.
For the first, the weights in \eqref{eq:weights} grow
exponentially with the number of vertices if all dimension
vectors are to be distinguished. The one-scheme proof uses a
single parity condition. For which incidence diagrams can one
isolate only the required ranks with polynomially bounded
matrix sizes? Second, the ratios in Theorem~\ref{main:C}
are a discrete sequence. Which other slopes allow simultaneous
realization with uniform splitting, simple source and natural
cohomology? Third, the individual Quot schemes can have
arbitrary singularities but the model also specifies particular
extension spaces. Can one prescribe finer deformation data
while retaining the two endpoint schemes of a flag?

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\end{document}